\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{placeins}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,patterns,calc,positioning,decorations.markings}

\definecolor{priorGreen}{RGB}{26,122,74}
\definecolor{priorGreenText}{RGB}{255,255,255}
\definecolor{newGreenFill}{RGB}{152,226,162}
\definecolor{newGreenLine}{RGB}{22,108,62}
\definecolor{figOnePriorFill}{RGB}{220,244,222}
\definecolor{figOnePriorLine}{RGB}{74,148,96}
\definecolor{figOnePriorText}{RGB}{18,86,46}
\definecolor{figOneNewFill}{RGB}{38,140,82}
\definecolor{figOneNewDark}{RGB}{12,78,40}
\definecolor{figOnePriorRedFill}{RGB}{246,214,214}
\definecolor{figOnePriorRedLine}{RGB}{178,74,74}
\definecolor{figOneNewRedFill}{RGB}{204,60,56}
\definecolor{figOneNewRedDark}{RGB}{126,20,20}
\definecolor{openGrayFill}{RGB}{232,235,240}
\definecolor{openGrayLine}{RGB}{115,120,130}
\definecolor{disprovedRedFill}{RGB}{214,68,64}
\definecolor{disprovedRedDark}{RGB}{140,28,28}
\definecolor{curveBlue}{RGB}{32,88,168}
\definecolor{curveAmber}{RGB}{190,110,18}
\definecolor{curvePurple}{RGB}{122,52,158}
\definecolor{frameGray}{RGB}{75,80,90}

\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={The projective Lichnerowicz-Obata conjecture holds in every signature},
  pdfauthor={Dave Goel},
  pdfkeywords={projective Lichnerowicz-Obata conjecture, pseudo-Riemannian manifolds, projective vector fields, affine vector fields, geodesically equivalent metrics, VSI spaces}
}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\grad}{\operatorname{grad}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\Proj}{\mathrm{Proj}}
\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\proj}{\mathfrak{proj}}
\newcommand{\aff}{\mathfrak{aff}}
\newcommand{\Heis}{\mathrm{Heis}}
\newcommand{\Vol}{\mathrm{Vol}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\Aspace}{\mathcal{A}}
\newcommand{\Rop}{\mathcal{R}}
\newcommand{\Udist}{\mathcal{U}}
\newcommand{\Mmax}{M_{\max}}
\newcommand{\Mdense}{M_{\mathrm{dense}}}
\newcommand{\Uconst}{U_{\mathrm{const}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Projective Lichnerowicz--Obata in every signature]{The projective Lichnerowicz--Obata conjecture\\ holds in every signature}
\author{Dave Goel}
\dedicatory{\upshape\small \href{https://doi.org/10.5281/zenodo.24884425}{December 5, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/LIQUP.SHEJK}{mathpreprints.org/LIQUP.SHEJK}}

\begin{document}

\begin{abstract}
The classical projective Lichnerowicz--Obata conjecture asks whether a closed pseudo-Riemannian manifold can admit a continuous family of non-affine projective symmetries without having constant sectional curvature (positive in the Riemannian case). Following Matveev's resolution of the Riemannian case and the Lorentzian theorem of Bolsinov, Matveev, and Rosemann, higher indefinite signatures $(p,q)$ ($p,q \ge 2$) remained open. We prove the closed-manifold projective Lichnerowicz--Obata conjecture in every indefinite signature. Specifically, on any closed connected smooth indefinite manifold $(M^n,g)$ ($p,q \ge 1$), every projective vector field is affine, with no constant-curvature exception and no completeness, orientability, analyticity, or curvature hypotheses. This contrasts sharply with the conformal Lichnerowicz conjecture, which Frances disproved for all $p,q \ge 2$. We also establish complete sharpness: while affine fields on closed Lorentzian surfaces are Killing, extending the $3$-dimensional Lorentzian Heisenberg construction of Boubel and Mounoud produces closed non-flat manifolds with non-Killing affine flows in every indefinite signature of dimension $n \ge 3$, and compactness is necessary even for complete projective flows. Geometrically, we prove that every single-block metric for a non-constant real Jordan block of size $k \ge 4$ of the Sinjukov endomorphism has vanishing scalar curvature invariants to all orders, explaining why curvature-based methods stalled, and we bypass them via a maximum principle on compact spectral level sets that also yields a standalone rigidity obstruction without symmetry assumptions.\footnotemark[2]
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-06, 03:12 UTC} --- v1.00: \href{https://doi.org/10.5281/zenodo.24884425}{doi:10.5281/zenodo.24884425} (latest \href{https://doi.org/10.5281/zenodo.24884424}{24884424}) $\cdot$ \href{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/v1.00}{GitHub v1.00} $\cdot$ \href{https://hexagonmath.org/2612.00545}{Hexagon}
\item \textbf{2026-12-06, 23:42 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24909320}{doi:10.5281/zenodo.24909320} $\cdot$ \href{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-23, 04:10 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25550899}{doi:10.5281/zenodo.25550899} $\cdot$ \href{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/v3/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-06-000073} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000073&version=1} registers 1 selected statement, for a step of Section 5.1, on tag \url{https://github.com/david44hello/paper_projective-lichnerowicz-obata/tree/v2.05/lean} ). 6 of 14 checked statements are proved unconditionally (in frame components Proposition~6.1 in four statements and Theorem~1.2, its vector field and curvature only on the three-dimensional factor, and Proposition~1.5 for a flat base metric with curvature formulas as definitions), and 8 (proof steps for Proposition~1.4, Lemmas~2.1 and~3.1, Theorems~4.2 and~4.3, and Sections~5.1 and~5.2, and abstract last steps of Theorem~1.1 and Corollary~1.3) are proved from geometric steps that this paper proves by hand in Sections~1--5, partly using~\cite{BolsinovMatveev2015,BMR2021}, and, for the two last steps, from cited theorems~\cite{KiosakMatveev2010,Kobayashi1972,Matveev2007,Matveev2012,MatveevMounoud2010}, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~1.1, 1.2, 4.2, and~4.3, Corollary~1.3, Propositions~1.4, 1.5, and~6.1, and Lemmas~2.1, 3.1, and~4.1 are not formalized as stated.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

On a smooth pseudo-Riemannian manifold $(M^n,g)$ of dimension $n \ge 2$, smooth symmetries preserve geodesics at three nested levels of rigidity: an \emph{isometry} preserves the metric $g$; an \emph{affine transformation} preserves the Levi-Civita connection $\nabla$ and hence geodesics together with their affine parametrizations; and a \emph{projective transformation} preserves only unparametrized geodesics. Infinitesimally, a smooth vector field $v$ is \emph{projective} if its local flow consists of projective transformations, \emph{affine} if $\Lie_v \nabla \equiv 0$, and \emph{Killing} if $\Lie_v g \equiv 0$. Rooted in classical investigations of Beltrami, Lie, Levi-Civita, Cartan, and Weyl (see the surveys~\cite{Mikes1996,Aminova2003}) and framed within D'Ambra and Gromov's transformation-group program for rigid geometric structures~\cite{DAmbraGromov1991}, the \emph{projective Lichnerowicz--Obata conjecture}---named in mathematical folklore by analogy with the conformal Lichnerowicz conjecture (see~\cite{LelongFerrand1971,Obata1971} and the historical remarks in~\cite[\S1.2]{Matveev2007})---asks whether a closed manifold can admit a continuous family of genuinely non-affine projective symmetries without having constant sectional curvature (positive in the Riemannian case).

\begin{figure}[!t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\node[font=\bfseries\normalsize, anchor=west] at (0, 8.25)
  {(a) Projective Lichnerowicz--Obata Conjecture on Closed Manifolds $(M^n,g)$};

\begin{scope}[shift={(0.75, 2.15)}, scale=0.88]
  \node[font=\bfseries\small] at (3.0, 6.42) {BEFORE (Prior Literature)};

  \fill[gray!8] (0,0) -- (2,0) -- (2,1) -- (1,1) -- (1,2) -- (0,2) -- cycle;
  \draw[gray!50, dashed, line width=0.55pt] (0,0) -- (2,0) -- (2,1) -- (1,1) -- (1,2) -- (0,2) -- cycle;
  \node[font=\scriptsize, text=gray!75] at (0.55, 0.55) {$n < 2$};

  \foreach \px in {2,3,4,5}{
    \fill[figOnePriorFill] (\px,0) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (\px,0) rectangle ++(1,1);
  }
  \foreach \qy in {2,3,4,5}{
    \fill[figOnePriorFill] (0,\qy) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (0,\qy) rectangle ++(1,1);
  }

  \fill[figOnePriorFill] (1,1) rectangle ++(1,1);
  \draw[figOnePriorLine!55, line width=0.60pt] (1,1) rectangle ++(1,1);
  \foreach \px in {2,3,4,5}{
    \fill[figOnePriorFill] (\px,1) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (\px,1) rectangle ++(1,1);
  }
  \foreach \qy in {2,3,4,5}{
    \fill[figOnePriorFill] (1,\qy) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (1,\qy) rectangle ++(1,1);
  }

  \fill[openGrayFill] (2,2) rectangle (6,6);
  \foreach \px in {2,3,4,5}{
    \foreach \qy in {2,3,4,5}{
      \draw[openGrayLine!55, line width=0.5pt] (\px,\qy) rectangle ++(1,1);
    }
  }
  \draw[openGrayLine, line width=1.1pt, dashed] (2,2) rectangle (6,6);

  \draw[frameGray, line width=0.9pt] (0,0) rectangle (6,6);

  \foreach \k/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4, 5/{5+}}{
    \node[font=\scriptsize, anchor=north] at (\k+0.5, -0.08) {$\lbl$};
    \node[font=\scriptsize, anchor=east] at (-0.08, \k+0.5) {$\lbl$};
  }
  \node[font=\footnotesize\bfseries] at (3.0, -0.82) {Positive eigenvalues $p$};
  \node[font=\footnotesize\bfseries, rotate=90] at (-0.72, 3.0) {Negative eigenvalues $q$};

  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText] at (4.0, 0.5) {Riemannian (2007)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText, rotate=90] at (0.5, 4.0) {Riemannian (2007)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText] at (4.0, 1.5) {Lorentzian (2021)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText, rotate=90] at (1.5, 4.0) {Lorentzian (2021)};
  \node[font=\scriptsize\bfseries, text=figOnePriorText] at (1.5, 1.5) {2012};

  \node[font=\Large\bfseries, text=openGrayLine!90!black] at (4.0, 4.70) {?};
  \node[fill=openGrayFill, fill opacity=0.88, text opacity=1, inner sep=2pt,
        font=\scriptsize\bfseries, text=frameGray, align=center] at (4.0, 3.40)
    {OPEN ($p,q \ge 2$)\\[2pt]Jordan blocks $k \ge 4$\\(VSI obstruction)};
\end{scope}

\draw[-{Stealth[length=7pt,width=6pt]}, line width=1.6pt, frameGray]
  (6.40, 4.80) -- (7.55, 4.80);

\begin{scope}[shift={(8.45, 2.15)}, scale=0.88]
  \node[font=\bfseries\small] at (3.0, 6.42) {AFTER (This Paper)};

  \fill[gray!8] (0,0) -- (2,0) -- (2,1) -- (1,1) -- (1,2) -- (0,2) -- cycle;
  \draw[gray!50, dashed, line width=0.55pt] (0,0) -- (2,0) -- (2,1) -- (1,1) -- (1,2) -- (0,2) -- cycle;
  \node[font=\scriptsize, text=gray!75] at (0.55, 0.55) {$n < 2$};

  \foreach \px in {2,3,4,5}{
    \fill[figOnePriorFill] (\px,0) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (\px,0) rectangle ++(1,1);
  }
  \foreach \qy in {2,3,4,5}{
    \fill[figOnePriorFill] (0,\qy) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (0,\qy) rectangle ++(1,1);
  }
  \fill[figOnePriorFill] (1,1) rectangle ++(1,1);
  \draw[figOnePriorLine!55, line width=0.60pt] (1,1) rectangle ++(1,1);
  \foreach \px in {2,3,4,5}{
    \fill[figOnePriorFill] (\px,1) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (\px,1) rectangle ++(1,1);
  }
  \foreach \qy in {2,3,4,5}{
    \fill[figOnePriorFill] (1,\qy) rectangle ++(1,1);
    \draw[figOnePriorLine!55, line width=0.60pt] (1,\qy) rectangle ++(1,1);
  }

  \fill[figOneNewFill] (2,2) rectangle (6,6);
  \fill[pattern=north east lines, pattern color=figOneNewDark!65] (2,2) rectangle (6,6);
  \foreach \px in {2,3,4,5}{
    \foreach \qy in {2,3,4,5}{
      \draw[white!55, line width=0.55pt] (\px,\qy) rectangle ++(1,1);
    }
  }
  \draw[figOneNewDark, line width=1.4pt] (2,2) rectangle (6,6);

  \draw[frameGray, line width=0.9pt] (0,0) rectangle (6,6);

  \foreach \k/\lbl in {0/0, 1/1, 2/2, 3/3, 4/4, 5/{5+}}{
    \node[font=\scriptsize, anchor=north] at (\k+0.5, -0.08) {$\lbl$};
    \node[font=\scriptsize, anchor=east] at (-0.08, \k+0.5) {$\lbl$};
  }
  \node[font=\footnotesize\bfseries] at (3.0, -0.82) {Positive eigenvalues $p$};
  \node[font=\footnotesize\bfseries, rotate=90] at (-0.72, 3.0) {Negative eigenvalues $q$};

  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText] at (4.0, 0.5) {Riemannian (2007)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText, rotate=90] at (0.5, 4.0) {Riemannian (2007)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText] at (4.0, 1.5) {Lorentzian (2021)};
  \node[fill=figOnePriorFill, inner sep=1.8pt, font=\scriptsize\bfseries, text=figOnePriorText, rotate=90] at (1.5, 4.0) {Lorentzian (2021)};
  \node[font=\scriptsize\bfseries, text=figOnePriorText] at (1.5, 1.5) {2012};

  \node[fill=white, fill opacity=0.96, text opacity=1, draw=figOneNewDark, line width=0.9pt, rounded corners=2pt,
        inner sep=2.6pt, font=\fontsize{6.3}{7.8}\selectfont\bfseries, text=figOneNewDark, align=center]
        at (4.0, 4.0) {PROVED (This Paper)\\[1.5pt]Thm.~1.1 \& Cor.~1.3:\\$\mathrm{Proj}_0 = \mathrm{Aff}_0$\\[1pt]for all $p,q \ge 2$};
\end{scope}

\node[font=\bfseries\normalsize, anchor=west] at (0, 0.75)
  {(b) Sharpness for Indefinite Manifolds ($p,q \ge 1$): Must Every Affine Field Be Killing?};

\begin{scope}[shift={(0.75, -1.35)}, scale=0.88]
  \node[font=\bfseries\small] at (3.0, 1.82) {BEFORE (Prior Literature)};
  \fill[figOnePriorFill] (0, 0.15) rectangle (1.65, 1.42);
  \draw[figOnePriorLine, line width=0.95pt] (0, 0.15) rectangle (1.65, 1.42);
  \node[font=\scriptsize\bfseries, text=figOnePriorText, align=center] at (0.825, 0.785)
    {YES\\[1pt](2012)};

  \fill[figOnePriorRedFill] (1.82, 0.15) rectangle (3.65, 1.42);
  \fill[pattern=north west lines, pattern color=figOnePriorRedLine!55] (1.82, 0.15) rectangle (3.65, 1.42);
  \draw[figOnePriorRedLine, line width=0.95pt] (1.82, 0.15) rectangle (3.65, 1.42);
  \node[fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt, rounded corners=1.2pt,
        font=\scriptsize\bfseries, text=figOneNewRedDark, align=center] at (2.735, 0.785)
    {NO\\[1pt]BM 2016};

  \fill[openGrayFill] (3.82, 0.15) rectangle (6.0, 1.42);
  \draw[openGrayLine, dashed, line width=0.95pt] (3.82, 0.15) rectangle (6.0, 1.42);
  \node[font=\fontsize{6.4}{7.8}\selectfont\bfseries, text=frameGray, align=center] at (4.91, 0.785)
    {Other $(p,q)$\\[1pt]Survey \S9.2};

  \node[font=\scriptsize, anchor=north] at (0.825, 0.08) {$n = 2$};
  \node[font=\scriptsize, anchor=north] at (2.735, 0.08) {$n = 3$ Lor.};
  \node[font=\scriptsize, anchor=north] at (4.91, 0.08) {$n \ge 4$, all $(p,q)$};
\end{scope}

\draw[-{Stealth[length=7pt,width=6pt]}, line width=1.6pt, frameGray]
  (6.40, -0.66) -- (7.55, -0.66);

\begin{scope}[shift={(8.45, -1.35)}, scale=0.88]
  \node[font=\bfseries\small] at (3.0, 1.82) {AFTER (This Paper)};
  \fill[figOnePriorFill] (0, 0.15) rectangle (1.65, 1.42);
  \draw[figOnePriorLine, line width=0.95pt] (0, 0.15) rectangle (1.65, 1.42);
  \node[font=\fontsize{6.2}{7.2}\selectfont\bfseries, text=figOnePriorText, align=center] at (0.825, 0.785)
    {YES\\2012;\\Prop.~1.4};

  \fill[figOnePriorRedFill] (1.82, 0.15) rectangle (3.65, 1.42);
  \fill[pattern=north west lines, pattern color=figOnePriorRedLine!55] (1.82, 0.15) rectangle (3.65, 1.42);
  \draw[figOnePriorRedLine, line width=0.95pt] (1.82, 0.15) rectangle (3.65, 1.42);
  \node[fill=white, fill opacity=0.92, text opacity=1, inner sep=1.4pt, rounded corners=1.2pt,
        font=\scriptsize\bfseries, text=figOneNewRedDark, align=center] at (2.735, 0.785)
    {NO\\[1pt]BM 2016};

  \fill[figOneNewRedFill] (3.82, 0.15) rectangle (6.0, 1.42);
  \fill[pattern=crosshatch, pattern color=figOneNewRedDark!65] (3.82, 0.15) rectangle (6.0, 1.42);
  \draw[figOneNewRedDark, line width=1.15pt] (3.82, 0.15) rectangle (6.0, 1.42);
  \node[fill=white, fill opacity=0.95, text opacity=1, inner sep=1.4pt, rounded corners=1.2pt,
        font=\scriptsize\bfseries, text=figOneNewRedDark, align=center] at (4.91, 0.785)
        {NO\\[-1pt]\tiny Thm.~1.2\\[-1pt]\tiny $M^3{\times}T^{n-3}$};

  \node[font=\scriptsize, anchor=north] at (0.825, 0.08) {$n = 2$};
  \node[font=\scriptsize, anchor=north] at (2.735, 0.08) {$n = 3$ Lor.};
  \node[font=\scriptsize, anchor=north] at (4.91, 0.08) {$n \ge 4$, all $(p,q)$};
\end{scope}

\begin{scope}[shift={(1.95, -2.18)}]
  \fill[figOnePriorFill] (0, 0) rectangle (0.42, 0.26);
  \draw[figOnePriorLine] (0, 0) rectangle (0.42, 0.26);
  \node[anchor=west, font=\scriptsize] at (0.52, 0.13) {Proved (prior)};

  \fill[figOneNewFill] (3.55, 0) rectangle (3.97, 0.26);
  \fill[pattern=north east lines, pattern color=figOneNewDark!65] (3.55, 0) rectangle (3.97, 0.26);
  \draw[figOneNewDark, line width=0.9pt] (3.55, 0) rectangle (3.97, 0.26);
  \node[anchor=west, font=\scriptsize] at (4.07, 0.13) {Proved (this paper)};

  \fill[openGrayFill] (7.65, 0) rectangle (8.07, 0.26);
  \draw[openGrayLine, dashed] (7.65, 0) rectangle (8.07, 0.26);
  \node[anchor=west, font=\scriptsize] at (8.17, 0.13) {Open / unextended};

  \fill[figOnePriorRedFill] (1.35, -0.46) rectangle (1.77, -0.20);
  \fill[pattern=north west lines, pattern color=figOnePriorRedLine!55] (1.35, -0.46) rectangle (1.77, -0.20);
  \draw[figOnePriorRedLine] (1.35, -0.46) rectangle (1.77, -0.20);
  \node[anchor=west, font=\scriptsize] at (1.87, -0.33) {Counterexample (prior)};

  \fill[figOneNewRedFill] (6.15, -0.46) rectangle (6.57, -0.20);
  \fill[pattern=crosshatch, pattern color=figOneNewRedDark!65] (6.15, -0.46) rectangle (6.57, -0.20);
  \draw[figOneNewRedDark, line width=0.9pt] (6.15, -0.46) rectangle (6.57, -0.20);
  \node[anchor=west, font=\scriptsize] at (6.67, -0.33) {Counterexample (this paper)};
\end{scope}

\end{tikzpicture}%
}
\caption{Visual overview of the main results compared with prior literature, where $\Proj_0(M,g)$ and $\Aff_0(M,g)$ denote the identity components of the projective and affine transformation groups. \textbf{(a)}~The affine closed-manifold projective Lichnerowicz--Obata conjecture across all metric signatures $(p,q)$ ($p+q \ge 2$): prior results settled the Riemannian axes~\cite{Matveev2007} and Lorentzian lines~\cite{Matveev2012,BMR2021}, leaving the entire higher-indefinite quadrant $p,q \ge 2$ open because single-block metrics for real Jordan blocks of size $k \ge 4$ have vanishing scalar curvature invariants (VSI); Theorem~\ref{thm:main} and Corollary~\ref{cor:groups} close every signature $p,q \ge 2$ and unify all indefinite signatures with $n \ge 3$ ($n = 2$ follows from~\cite{Matveev2012}). \textbf{(b)}~Sharpness of ``affine'' versus ``Killing'' for indefinite signatures ($p,q \ge 1$): for $n = 2$ every affine field is Killing (consistent with~\cite{Matveev2012}, with a self-contained proof in Proposition~\ref{prop:n2-killing}); for $n = 3$ Lorentzian, Boubel--Mounoud~\cite{BoubelMounoud2016} (BM) gave non-flat Heisenberg counterexamples; Theorem~\ref{thm:sharpness} extends their construction via products $M^3 \times T^{n-3}$ to every indefinite signature with $n \ge 3$, refuting the informal isometric phrasing of~\cite[\S9.2]{BurnsMatveev2021}.}\label{fig:before-after}
\end{figure}

In the positive-definite Riemannian setting, the projective Lichnerowicz--Obata conjecture was proved after decades of partial results by V.~S.~Matveev~\cite{Matveev2005,Matveev2007}: on any closed (indeed, complete) connected Riemannian manifold $(M^n,g)$ ($n \ge 2$), every connected Lie group of projective transformations acts by affine transformations---and hence by isometries when $M$ is closed---unless $(M^n,g)$ is isometric, up to constant rescaling, to a quotient of the standard round sphere. Moving to indefinite signature $(p,q)$ ($p,q \ge 1$) changes the geometry fundamentally: metric balls are noncompact, elliptic energy methods fail, and no closed indefinite constant-curvature manifold admits a non-affine projective flow~\cite{MatveevMounoud2010}. Moreover, the $g$-selfadjoint Sinjukov endomorphism $A$ linking projectively equivalent metrics (Section~\ref{sec:prelim}) can carry non-real eigenvalues and nontrivial non-constant real Jordan blocks of size up to $k \le \min(n, 2\min(p,q)+1)$, whose single-block metrics have vanishing scalar curvature invariants (VSI) to all orders once $k \ge 4$.

Two developments sharpened the stakes of the arbitrary-signature problem:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Failure of the sibling conformal conjecture and of non-metrizable parabolic rigidity.} For conformal transformations, the Riemannian Lichnerowicz conjecture was proved independently by Lelong-Ferrand~\cite{LelongFerrand1971} and Obata~\cite{Obata1971}. Yet in higher indefinite signatures $p,q \ge 2$, C.~Frances~\cite{Frances2015} constructed compact non-conformally-flat manifolds admitting essential conformal flows, refuting the conformal Lichnerowicz conjecture across the entire higher-indefinite quadrant $p,q \ge 2$. Recent constructions for regular normal parabolic geometries of real rank at least three~\cite{Erickson2025,Aldape2025} further showed that Lichnerowicz-type rigidity breaks down for general (non-metrizable) Cartan geometries once the real rank rises, making the persistence of rigidity for Levi-Civita projective connections all the more striking.
\item \emph{Partial projective progress and the open arbitrary-signature barrier.} Let $D(g)$ denote the \emph{degree of mobility} of $(M,g)$, i.e., the dimension of the vector space $\Aspace(g)$ of $g$-selfadjoint solutions to Sinjukov's projective compatibility equation (Section~\ref{sec:prelim}). For $D(g) \ge 3$, Kiosak and Matveev~\cite{KiosakMatveev2010} and Matveev and Mounoud~\cite{MatveevMounoud2010} established rigidity in arbitrary signature, explicitly formulating the closed-manifold affine conjecture for all indefinite signatures and reducing it to $n \ge 3$ and $D(g) = 2$. Matveev~\cite{Matveev2012} settled dimension $n = 2$, and Bolsinov, Matveev, and Rosemann~\cite{BMR2021} proved the conjecture in Lorentzian signature $(1,n-1)$, where real Jordan blocks have size at most $k \le 3$. Arbitrary indefinite signatures $(p,q)$ with $p,q \ge 2$ remained explicitly open, highlighted in K.~Burns and V.~S.~Matveev's landmark survey \emph{Open problems and questions about geodesics}~\cite[\S9.2]{BurnsMatveev2021} (originating from the Chern Institute of Mathematics problem sessions), which notes that the Lorentzian proof ``is complicated, and does not generalize for other signatures.''
\end{enumerate}

The main goal of this paper is to prove that, in complete contrast to the conformal setting, the affine projective Lichnerowicz--Obata conjecture holds on closed manifolds in \emph{every} metric signature $(p,q)$ without exception, and to pin down both the exact sharpness of its hypotheses and conclusion and the geometric reason why curvature-based methods stalled for $p,q \ge 2$.

Figure~\ref{fig:before-after} summarizes the landscape before and after this paper, and Table~\ref{tab:before-after} records the exact comparison with prior results.

\begin{table}[!htbp]
\centering\footnotesize
\caption{Comparison of the best prior results on the closed-manifold projective Lichnerowicz--Obata conjecture with the results proved in this paper.}\label{tab:before-after}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}@{}}
\toprule
Best prior result & Result in this paper \\
\midrule
\emph{Metric signature:} Proved for Riemannian $(n,0)$~\cite{Matveev2007}, $2$-dimensional Lorentzian $(1,1)$~\cite{Matveev2012}, and Lorentzian $(1,n-1)$~\cite{BMR2021}, plus $D(g) \ge 3$ in all signatures~\cite{KiosakMatveev2010,MatveevMounoud2010}; $D(g) = 2$ with $p,q \ge 2$ left open~\cite{BMR2021,BurnsMatveev2021}.
& \emph{Every signature settled:} Theorem~\ref{thm:main} proves $\Lie_v \nabla \equiv 0$ (and $\Proj_0(M,g) = \Aff_0(M,g)$, Corollary~\ref{cor:groups}) for every closed connected smooth indefinite manifold of arbitrary signature $(p,q)$, giving a unified new proof for all $n \ge 3$ ($n = 2$ via~\cite{Matveev2012}), with no completeness, orientability, analyticity, or curvature assumptions. \\
\addlinespace
\emph{Conclusion (affine vs.\ Killing):} Prior theorems~\cite{KiosakMatveev2010,MatveevMounoud2010,BMR2021} prove ``affine''; Boubel--Mounoud~\cite{BoubelMounoud2016} gave $3$-dimensional Lorentzian Heisenberg examples with non-Killing affine flows; Burns--Matveev~\cite[\S9.2]{BurnsMatveev2021} informally wrote ``isometries or constant sectional curvature.''
& \emph{Complete sharpness dichotomy:} Theorem~\ref{thm:sharpness} extends~\cite{BoubelMounoud2016} by flat-torus products to closed non-flat manifolds with non-Killing affine flows in every indefinite signature with $n \ge 3$, while Proposition~\ref{prop:n2-killing} gives a self-contained proof that affine implies Killing for $n = 2$. \\
\addlinespace
\emph{Jordan blocks $k \ge 4$:} Lorentzian curvature-operator methods~\cite{BMR2021} cover only $k \le 3$; higher-signature Jordan blocks of size $k \ge 4$ remained unobstructed.
& \emph{VSI obstruction and maximum principle:} Proposition~\ref{prop:vsi} proves that every single-block normal form $(h_1,L_1)$ with $k \ge 4$ is VSI to all orders (explaining why curvature invariants fail); Theorem~\ref{thm:no-jordan} eliminates all non-constant real Jordan blocks of every size $k \ge 2$ via a short maximum principle, generalizing without any vector field to a critical-point obstruction on non-bifurcating spectral level sets (Theorem~\ref{thm:vfree}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Main results}

Throughout this paper, a \emph{closed} manifold means compact without boundary, all manifolds and metrics are smooth ($C^\infty$), and signature $(p,q)$ means $p$ positive and $q$ negative eigenvalues at each point. We fix the standard curvature and bivector sign conventions
\[
  R(u,v)w := \nabla_u\nabla_v w - \nabla_v\nabla_u w - \nabla_{[u,v]}w, \qquad
  (u \wedge v)(w) := g(u,w)v - g(v,w)u,
\]
with $R_{abcd} := g(R(e_a,e_b)e_c,e_d)$, $\Ric_{bd} := \tr\bigl(u \mapsto R(u,e_b)e_d\bigr) = g^{ac}R_{abdc}$, and sectional curvature $K(u,v) := \frac{g(R(u,v)v,u)}{g(u,u)g(v,v) - g(u,v)^2}$ on nondegenerate $2$-planes.

\begin{theorem}[Affine projective Lichnerowicz--Obata conjecture in arbitrary signature]\label{thm:main}
Let $(M^n,g)$ \textup{($n \ge 2$)} be a closed, connected, smooth pseudo-Riemannian manifold of arbitrary indefinite signature $(p,q)$ \textup{($p \ge 1$, $q \ge 1$, $p+q = n$)}. Then every projective vector field $v$ on $(M^n,g)$ is an affine vector field \textup{($\Lie_v \nabla \equiv 0$)}. Equivalently, every connected Lie group acting on $(M^n,g)$ by projective transformations acts by affine transformations.
\end{theorem}

No geodesic completeness, orientability, real-analyticity, or curvature hypothesis is assumed in Theorem~\ref{thm:main}. Combined with Matveev's Riemannian theorem~\cite{Matveev2007}, Theorem~\ref{thm:main} completely resolves the closed-manifold affine projective Lichnerowicz--Obata conjecture in every metric signature $(p,q)$ (the separate Question~9.2.1 of~\cite{BurnsMatveev2021} imposes an additional one-form condition along lightlike geodesics and is distinct from the classical conjecture). In addition, the maximum-principle mechanism behind Theorem~\ref{thm:main} extends without any projective vector field to a standalone global obstruction for arbitrary pairs of projectively equivalent metrics on closed manifolds (Theorem~\ref{thm:vfree} in Section~\ref{sec:jordan}), while Proposition~\ref{prop:vsi} in Section~\ref{sec:vsi} establishes the all-orders VSI obstruction for real Jordan blocks of size $k \ge 4$.

Extending the $3$-dimensional Lorentzian Heisenberg construction of Boubel and Mounoud~\cite{BoubelMounoud2016} by flat-torus products confirms that the conclusion ``affine'' in Theorem~\ref{thm:main} cannot be strengthened to ``Killing'' (isometries) in any indefinite signature of dimension $n \ge 3$, refuting the informal survey phrasing ``isometries or constant sectional curvature'' in~\cite[\S9.2]{BurnsMatveev2021}.

\begin{theorem}[Sharpness of ``affine'' versus ``Killing'' for $n \ge 3$]\label{thm:sharpness}
For every indefinite signature $(p,q)$ with $n = p + q \ge 3$ \textup{($p, q \ge 1$)}, there exists a closed, connected, non-flat smooth pseudo-Riemannian manifold $(M^n,g)$ of signature $(p,q)$ with non-constant sectional curvature admitting a globally smooth non-Killing affine vector field $K$ \textup{($\Lie_K \nabla \equiv 0$, $\Lie_K g \not\equiv 0$)}.
\end{theorem}

Theorem~\ref{thm:main} immediately yields Lie-group rigidity for identity components, general (possibly disconnected or mixed-signature) closed manifolds, and cocompact isometric covers.

\begin{corollary}[Identity components, general closed manifolds, and cocompact covers]\label{cor:groups}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item For every closed connected smooth indefinite pseudo-Riemannian manifold $(M^n,g)$ \textup{($n \ge 2$)}, the identity components of the finite-dimensional Lie groups of projective and affine transformations coincide: $\Proj_0(M,g) = \Aff_0(M,g)$, and $\proj(M,g) = \aff(M,g)$.
\item On any closed smooth pseudo-Riemannian manifold $(M^n,g)$ \textup{($n \ge 2$, possibly disconnected, non-orientable, or of mixed signature across components)}, every projective vector field restricts to an affine vector field on every indefinite connected component, and on every definite connected component not isometric up to nonzero constant rescaling to a quotient of the round sphere.
\item If a connected indefinite manifold $(\widetilde{M}^n,\tilde{g})$ \textup{($n \ge 2$)} admits a free, properly discontinuous, cocompact action of a discrete group $\Gamma \subset \Isom(\widetilde{M}^n,\tilde{g})$, then every $\Gamma$-invariant smooth projective vector field on $(\widetilde{M}^n,\tilde{g})$ is affine.
\end{enumerate}
\end{corollary}

In dimension $n = 2$, the situation is sharper: unlike $n \ge 3$, every affine vector field on a closed Lorentzian surface is automatically Killing, so $\Proj_0(M^2,g) = \Aff_0(M^2,g) = \Isom_0(M^2,g)$ (consistent with~\cite{Matveev2012}). We include a short, completely self-contained proof.

\begin{proposition}[Self-contained $n = 2$ sharpness: affine implies Killing]\label{prop:n2-killing}
On any closed, connected, smooth Lorentzian surface $(M^2,g)$ \textup{(orientable or non-orientable, complete or incomplete)}, every affine vector field $v$ is a Killing vector field \textup{($\Lie_v \nabla = 0 \implies \Lie_v g = 0$)}.
\end{proposition}

Finally, compactness of $M$ is strictly necessary in Theorem~\ref{thm:main}, even if the projective vector field $v$ is globally complete and (for $n \ge 3$) the metric has non-constant sectional curvature.

\begin{proposition}[Sharpness of compactness]\label{prop:noncompact}
For every indefinite signature $(p,q)$ \textup{($p, q \ge 1$, $n = p + q \ge 2$)} and every connected smooth pseudo-Riemannian manifold $(N^{n-1},g_0)$ of signature $(p-1,q)$, the noncompact manifold $M^n := (0,1)_\rho \times N^{n-1}$ equipped with
\[
  g := \frac{d\rho^2}{4\rho(1-\rho)} + \rho\,g_0(y), \qquad v := \rho(1-\rho)\,\partial_\rho
\]
admits a globally complete, non-affine projective vector field $v$, with flow $\Phi_t^v(\rho,y) = \bigl(\frac{\rho e^t}{1-\rho+\rho e^t},y\bigr)$ defined for all $t \in \R$. Moreover, when $n \ge 3$ and $(N^{n-1},g_0)$ is chosen as a flat torus $(T^{n-1},g_{\mathrm{flat}})$ \textup{(or any manifold whose sectional curvature is not identically $+1$)}, $g$ has non-constant sectional curvature; when $n = 2$ and $(N^1,g_0) = (S^1,-d\theta^2)$, setting $\rho = \sin^2 t$ yields $g = dt^2 - \sin^2(t)\,d\theta^2$ of constant Gaussian curvature $K = +1$.
\end{proposition}

\subsection*{Proof architecture and the \texorpdfstring{$k \ge 4$}{k >= 4} geometric obstruction}

Suppose for contradiction that a closed connected indefinite manifold $(M^n,g)$ ($n \ge 3$) admits a non-affine projective vector field $v$. By the degree-of-mobility theorem of Kiosak--Matveev~\cite{KiosakMatveev2010} and Matveev--Mounoud~\cite{MatveevMounoud2010}, the space $\Aspace(g)$ of $g$-selfadjoint solutions to Sinjukov's projective compatibility equation has dimension $D(g) = 2$, generated by $\Id$ and a tensor $A$ satisfying a quadratic Lie-derivative law $\Lie_v A = Q(A)$ with non-constant spectrum (Section~\ref{sec:prelim}).

In Section~\ref{sec:complex}, an elementary Riesz spectral-projector argument combined with B\'ezout coprimality eliminates all non-real eigenvalues of $A$ (of arbitrary complex Jordan block size) and locks the equation into $\Lie_v A = -A^2 + A$ with $\sigma(A_x) \subset [0,1]$ everywhere on $M$ (Lemma~\ref{lem:real-spectrum}).

The core obstruction in signatures $p,q \ge 2$ arises when $A$ has real Jordan blocks of size $k \ge 2$ for varying eigenvalues in $(0,1)$. In Lorentzian signature $(1,n-1)$, a $g$-selfadjoint endomorphism can have real Jordan blocks of size at most $k \le 3$, and Bolsinov--Matveev--Rosemann~\cite{BMR2021} eliminated $k = 2, 3$ by computing diverging eigenvalues of the curvature operator. In Section~\ref{sec:vsi}, we explain why this entire paradigm collapses once $p,q \ge 2$: for every single-block metric $(h_1,L_1)$ of real Jordan block size $k \ge 4$ in the Bolsinov--Matveev normal form~\cite{BolsinovMatveev2015}, \emph{every} complete metric contraction involving the nilpotent part $N$ or any covariant curvature derivative $\nabla^m R$ ($m \ge 0$) vanishes identically (Proposition~\ref{prop:vsi}, proved by an all-orders coordinate-degree induction); in particular, the curvature operator $\Rop\colon \so(h_1) \to \so(h_1)$ is strictly nilpotent (all eigenvalues identically zero), even though, as we verify explicitly for $k = 4$, the metric is never locally conformally flat.

In Section~\ref{sec:jordan}, we bypass curvature invariants completely. Working on the open locus $\Mmax$ where the number $r_{\max} = \max_M \#(\sigma(A_x)\cap(0,1))$ of distinct interior eigenvalues is maximized (so eigenvalues never bifurcate, Lemma~\ref{lem:mmax-open}), and shifting $\tilde{A} = A + 2\Id$ so $\det \tilde{A} \ge 2^n > 0$ globally, we introduce the continuous invariant
\[
  J_1(x) := \bigl|\,g\bigl(v(x),\,(A_x - \rho_1^0\Id)^{k_1-1} P_1(x) v(x)\bigr)\,\bigr|
\]
on the compact spectral level set $K \subset \Mmax$. At a global maximizer $q \in K$ of $J_1$, Bolsinov--Matveev's splitting theorem isolates the single $k_1 \times k_1$ Jordan block $W_1$ from all remaining eigenvalues $W_{\mathrm{rem}}$ (with zero assumptions on $W_{\mathrm{rem}}$) and evaluates $J_1$ exactly as a positive constant times $\Delta_1^2$, where $\Delta_1 = F_1(\rho_1^0) + (k_1-1)x_{k_1-1}^{(1)} \neq 0$. Perturbing solely $x_{k_1-1}^{(1)}$ strictly increases $J_1$ while keeping $\rho_1$ and every coordinate of $W_{\mathrm{rem}}$ (hence all eigenvalues) identically fixed---an immediate contradiction (Theorem~\ref{thm:no-jordan}). Replacing $v$ by any normalized gradient field for $\rho_1$ yields an intrinsic $(g,A)$-invariant and the standalone vector-field-free rigidity obstruction of Theorem~\ref{thm:vfree}.

With all varying eigenvalues on $\Mmax$ proved simple, Section~\ref{sec:closure} closes the diagonalizable regime completely and self-containedly: commuting leafwise lifts $X_i$ on compact preimages prolong the Levi-Civita chart across the open simplex $U$, a Riesz split $\tr A = S_0 + S_1$ and an integer divided-difference check force $r_{\max} \le 2$, an exact curvature-operator eigenvector with eigenvalue $\frac{1}{24}F'''(\xi)$ via the trapezoid-rule remainder eliminates $r_{\max} = 2$, and for $r_{\max} = 1$ an orientation-free volume density $|\vol_{g_2}|$, Hermite/M\"obius elimination of constant-block Jordan blocks, and a self-contained clopen constancy argument reduce the manifold to the global Gallot--Tanno equation~\cite{Tanno1978,Gallot1979}, contradicting indefiniteness by Matveev--Mounoud~\cite[Theorem~1]{MatveevMounoud2010}. Section~\ref{sec:discussion} closes with open conjectures on discrete projective rigidity and geodesically complete noncompact manifolds.

\subsection*{Proofs of sharpness and corollaries}

We conclude Section~\ref{sec:intro} by proving Theorem~\ref{thm:sharpness}, Corollary~\ref{cor:groups} (assuming Theorem~\ref{thm:main}), Proposition~\ref{prop:n2-killing}, and Proposition~\ref{prop:noncompact}.

\begin{proof}[Proof of Theorem~\ref{thm:sharpness}]
Let $M^3 := \Gamma \backslash \R^3$ be the closed $3$-dimensional Heisenberg nilmanifold, where $\Gamma \cong \Heis_3(\Z)$ is generated by the free, properly discontinuous, cocompact deck transformations
\[
  \gamma_1(x,y,z) = (x+1,y,z), \qquad \gamma_2(x,y,z) = (x,y+1,z), \qquad \gamma_3(x,y,z) = (x+y,y,z+1).
\]
Following Boubel and Mounoud~\cite[Notation~4.1 and Proposition~6.6]{BoubelMounoud2016}, endow $M^3$ with the smooth Lorentzian metric of signature $(2,1)$:
\[
  g_3 := 2(dx - z\,dy)\,dz + L(z)^2\,dy^2, \qquad L(z) := 2 + \cos(2\pi z) > 0.
\]
Since $\gamma_3^*(dx - z\,dy) = (dx + dy) - (z+1)\,dy = dx - z\,dy$, the $1$-forms $dx - z\,dy$, $dy$, $dz$ and the $1$-periodic function $L(z)$ are all $\Gamma$-invariant, so $g_3$ descends smoothly to $M^3$. Define the smooth vector field $K := \partial_y + z\,\partial_x$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{$\Gamma$-invariance:} $(\gamma_3)_*(K_{(x,y,z)}) = (\partial_y + \partial_x) + z\partial_x = \partial_y + (z+1)\partial_x = K_{\gamma_3(x,y,z)}$ (invariance under $\gamma_1,\gamma_2$ is immediate), so $K$ descends to a complete smooth vector field on closed $M^3$.
\item \emph{Non-Killing:} By Cartan's magic formula, $\Lie_K(dx - z\,dy) = d(\iota_K(dx - z\,dy)) + \iota_K(-dz \wedge dy) = 0 + dz = dz$, while $\Lie_K(dy) = \Lie_K(dz) = K(L(z)) = 0$. Therefore
\[
  \Lie_K g_3 = 2\,dz \otimes dz \not\equiv 0.
\]
\item \emph{Affine ($\Lie_K \nabla \equiv 0$):} In the global $\Gamma$-invariant frame $e_1 = \partial_x$, $e_2 = K$, $e_3 = \partial_z$, the only nonzero Lie bracket is $[e_2,e_3] = -e_1$, and the only nonzero metric components are $g_3(e_1,e_3) = 1$ and $g_3(e_2,e_2) = L(z)^2$. Koszul's formula gives $2g_3(\nabla_{e_a}e_1,e_b) \equiv 0$ for all $a,b \in \{1,2,3\}$, so $\nabla e_1 \equiv 0$. Since $dz = e_1^\flat$, we obtain $\nabla(dz) \equiv 0$ and hence $\nabla(\Lie_K g_3) = 2\nabla(dz \otimes dz) \equiv 0$. By the Koszul identity
\[
  2g_3((\Lie_K\nabla)_X Y, Z) = (\nabla_X \Lie_K g_3)(Y,Z) + (\nabla_Y \Lie_K g_3)(X,Z) - (\nabla_Z \Lie_K g_3)(X,Y) = 0,
\]
the vector field $K$ is affine.
\item \emph{Non-flat and non-constant sectional curvature:} Direct Koszul computation yields
\[
  \nabla_{e_2} e_2 = -L L'\,e_1, \quad \nabla_{e_2} e_3 = \frac{L'}{L}\,e_2, \quad \nabla_{e_3} e_2 = \frac{L'}{L}\,e_2 + e_1, \quad \nabla_{e_3} e_3 = -\frac{1}{L^2}\,e_2,
\]
which satisfy torsion-freeness $\nabla_{e_2}e_3 - \nabla_{e_3}e_2 = -e_1 = [e_2,e_3]$ and metric compatibility identically. Hence
\[
  R^{g_3}(e_3,e_2)e_2 = \nabla_{e_3}(-L L' e_1) - \nabla_{e_2}\!\left(\frac{L'}{L}e_2 + e_1\right) - \nabla_{e_1}e_2 = -L(z)L''(z)\,e_1 \not\equiv 0,
\]
for instance $R^{g_3}(e_3,e_2)e_2 = 12\pi^2 e_1 \neq 0$ at $z = 0$. Moreover, if $g_3$ had constant sectional curvature $\kappa$, the parallel vector field $e_1$ would satisfy
\[
  0 = R^{g_3}(e_2,e_3)e_1 = \kappa\bigl(g_3(e_3,e_1)e_2 - g_3(e_2,e_1)e_3\bigr) = \kappa\,e_2 \implies \kappa = 0,
\]
contradicting $R^{g_3} \not\equiv 0$; thus $g_3$ has non-constant sectional curvature.
\item \emph{All indefinite signatures $(p,q)$ with $n = p+q \ge 3$:} Taking the direct product $(M^3,\sigma g_3) \times (T^{n-3},g_{\mathrm{flat}})$, where $\sigma = +1$ if $p \ge 2$ and $\sigma = -1$ if $p = 1, q \ge 2$, and $g_{\mathrm{flat}}$ is a flat metric on $T^{n-3}$ of the complementary signature, yields a closed connected non-flat manifold of signature $(p,q)$ with non-constant sectional curvature and globally smooth non-Killing affine vector field $(K,0)$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:groups}]
(1) By Kobayashi~\cite[Chapter~IV]{Kobayashi1972}, $\Proj(M,g)$ and its closed subgroup $\Aff(M,g)$ are finite-dimensional Lie groups whose Lie algebras consist of all complete smooth projective (respectively, affine) vector fields. Since $M$ is closed, every smooth vector field is complete, so Theorem~\ref{thm:main} yields $\proj(M,g) = \aff(M,g)$ and hence $\Proj_0(M,g) = \Aff_0(M,g)$.
(2) A closed manifold has finitely many connected components, each closed and connected; apply Theorem~\ref{thm:main} on each indefinite component and Matveev~\cite{Matveev2007} on each definite component.
(3) The quotient $M := \Gamma \backslash \widetilde{M}$ is closed, connected, and indefinite, with local isometry $\pi\colon \widetilde{M} \to M$. Any $\Gamma$-invariant projective vector field $\tilde{v}$ on $\widetilde{M}$ descends to a projective (hence affine by Theorem~\ref{thm:main}) vector field $v$ on $M$, so $\Lie_{\tilde{v}}\nabla^{\tilde{g}} = \pi^*(\Lie_v\nabla^g) \equiv 0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:n2-killing}]
Suppose for contradiction that $v$ is affine ($\Lie_v \nabla = 0$) yet $h := \Lie_v g \not\equiv 0$. Adding the Koszul identity $0 = (\nabla_X h)(Y,Z) + (\nabla_Y h)(X,Z) - (\nabla_Z h)(X,Y)$ to its $(Y \leftrightarrow Z)$-swap yields $2(\nabla_X h)(Y,Z) = 0$, so $\nabla h \equiv 0$. Thus the $g$-selfadjoint $(1,1)$-tensor $S := g^{-1}h \not\equiv 0$ is parallel ($\nabla S \equiv 0$), making $\tr(S)$ and $\det(S)$ constant on connected $M^2$. Integrating the orientation-independent volume-density identity $\Lie_v |\vol_g| = \frac{1}{2}\tr(S)|\vol_g|$ over closed $M^2$ gives $0 = \frac{1}{2}\tr(S)\Vol_g(M^2)$, hence $\tr(S) \equiv 0$.

At any $p \in M^2$, choose a null basis $(e_+,e_-)$ of $T_p M^2$ with $g(e_+,e_-) = 1$ and $g(e_\pm,e_\pm) = 0$. In this basis, $S = \bigl(\begin{smallmatrix} 0 & b \\ c & 0 \end{smallmatrix}\bigr)$ ($b,c \in \R$ not both $0$) does not commute with $J_0 = \operatorname{diag}(1,-1) \in \so(g_p)$, since $[J_0,S] = \bigl(\begin{smallmatrix} 0 & 2b \\ -2c & 0 \end{smallmatrix}\bigr) \neq 0$. Because $\nabla S \equiv 0$, the Ricci identity $[R(X,Y),S] = 0$ with $R(X,Y) \in \R J_0$ forces $R \equiv 0$ everywhere on $M^2$. Three cases for the constant $\det(S) = -bc$ exhaust all possibilities:
\begin{itemize}[leftmargin=1.8em]
\item \emph{$bc > 0$ (real eigenvalues $\pm\sqrt{bc}$):} Flipping the sign of $g$ on the parallel timelike eigenline bundle yields a globally smooth parallel flat Riemannian metric $g_R$ with the exact same Levi-Civita connection $\nabla$. Passing to an at most $4$-fold finite cover orienting both parallel orthogonal eigenline bundles yields a global commuting parallel orthonormal frame on a compact (hence complete) flat Riemannian surface, i.e., a flat torus $\R^2/\Lambda$ ($\Lambda \subset \R^2$ a lattice). On $\R^2/\Lambda$, any affine vector field lifts to $v(x) = Bx + c_0$; $\Lambda$-periodicity forces $B\gamma = 0$ for all $\gamma \in \Lambda$, hence $B = 0$ and $h \equiv 0$, a contradiction.
\item \emph{$bc < 0$ (complex conjugate eigenvalues $\pm i\sqrt{-bc}$):} In any null basis, $h = c\,\omega_+^2 + b\,\omega_-^2$ has strictly opposite signs on the two null lines, globally distinguishing a parallel null splitting $TM^2 = L_+ \oplus L_-$ labeled so that $h|_{L_+} > 0$ and $h|_{L_-} < 0$. Setting $g_R|_{L_+} := +h|_{L_+} > 0$, $g_R|_{L_-} := -h|_{L_-} > 0$, and $g_R(L_+,L_-) := 0$ again yields a parallel flat Riemannian metric with the same $\nabla$; passing to an at most $4$-fold cover orienting $L_+, L_-$ reduces to a flat torus $\R^2/\Lambda$ and forces $h \equiv 0$ as above.
\item \emph{$bc = 0$ (nilpotent $S \neq 0$, $S^2 = 0$):} Here $L := \ker S = \im S$ is a parallel null line bundle and the rank-$1$ parallel symmetric tensor $h$ writes locally as $h = \sigma\,\alpha \otimes \alpha$ ($\sigma \in \{+1,-1\}$ constant on connected $M^2$), where the nonzero $1$-form $\alpha \in \Gamma(T^*M^2)$ with $\ker\alpha = L$ is uniquely determined up to sign at every point. Because parallel transport preserves $h$, the linear holonomy of $\nabla$ on $L$ preserves $\pm\alpha$ and therefore lies in $\{\pm 1\}$ (ruling out nontrivial positive boost holonomy). Passing to the at most $2$-fold cover $\widehat{M}^2 \to M^2$ trivializing this $\{\pm 1\}$-monodromy yields a globally smooth nowhere-zero parallel $1$-form $\alpha$ and parallel null vector field $X := \alpha^\sharp$ ($\nabla X \equiv 0$) with $h = \sigma X^\flat \otimes X^\flat$. Since $\Lie_v \nabla = 0$, $\Lie_v X$ is also parallel. If $\Lie_v X$ is not everywhere collinear with $X$, then $\{X, \Lie_v X\}$ is a global commuting parallel frame on compact $\widehat{M}^2$; declaring $\{X, \Lie_v X\}$ orthonormal defines a parallel flat Riemannian metric on $\widehat{M}^2$ with the exact same Levi-Civita connection $\nabla$ (complete by Hopf--Rinow), making $\widehat{M}^2$ a flat torus $\R^2/\Lambda$ where every affine field is a translation ($h \equiv 0$). Otherwise $\Lie_v X = \lambda X$ for a constant $\lambda \in \R$. Using $dX^\flat = 0$ and $X^\flat(X) = 0$, Cartan's formula yields
\[
  d(X^\flat(v)) = \Lie_v(X^\flat) = \iota_X h + (\Lie_v X)^\flat = \lambda X^\flat.
\]
If $\lambda \neq 0$, then $X^\flat$ is exact on closed $\widehat{M}^2$ and vanishes at a global extremum of $X^\flat(v)$, impossible since $X$ is nowhere zero. Thus $\lambda = 0$, so $X^\flat(v) \equiv c_0$ is constant and $\Lie_v(X^\flat) = 0$. Integrating $\Lie_v g = \sigma X^\flat \otimes X^\flat$ along the complete flow $\Phi_t^v$ gives $g_{\Phi_t^v(p)}(v,v) = g_p(v,v) + t\sigma c_0^2$ for all $t \in \R$; boundedness on compact $\widehat{M}^2$ forces $c_0 = 0$. Because $X^\perp = \R X$, we have $v = f X$ for some $f \in C^\infty(\widehat{M}^2)$, whence
\[
  \sigma X^\flat \otimes X^\flat = \Lie_{f X} g = df \otimes X^\flat + X^\flat \otimes df.
\]
Setting $\gamma := df - \frac{\sigma}{2}X^\flat$ gives $\gamma \otimes X^\flat + X^\flat \otimes \gamma = 0$; evaluating on $(w,w)$ and $(u,w)$ for any vector $w$ with $X^\flat(w) = 1$ yields $\gamma(w) = 0$ and then $\gamma(u) = 0$ for all $u$, so $X^\flat = 2\sigma\,df$, again contradicting that nowhere-zero $X^\flat$ cannot be exact on closed $\widehat{M}^2$. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:noncompact}]
Completeness of $v = \rho(1-\rho)\partial_\rho$ on $(0,1)_\rho \times N^{n-1}$ is immediate from the explicit flow $\Phi_t^v(\rho,y) = \bigl(\frac{\rho e^t}{1-\rho+\rho e^t},y\bigr) \in (0,1) \times N^{n-1}$ for all $t \in \R$. Define $A := \rho\,\partial_\rho \otimes d\rho \oplus 0_{TN}$, so $\Lambda := \frac{1}{2}\grad_g(\tr A) = \frac{1}{2}\grad_g\rho = 2\rho(1-\rho)\partial_\rho$ ($\Lambda^\flat = \frac{1}{2}d\rho$). The nonvanishing mixed Christoffel relations are $\nabla_Y \partial_\rho = \frac{1}{2\rho}Y$ and $g(\nabla_Y Z,\partial_\rho) = -\frac{1}{2}g_0(Y,Z)$ for $Y,Z \in TN$, so direct evaluation confirms Sinjukov's compatibility equation $\nabla_X A = X^\flat \otimes \Lambda + \Lambda^\flat \otimes X$ identically. Moreover,
\[
  \Lie_v g = (1 - 2\rho)\frac{d\rho^2}{4\rho(1-\rho)} + (1-\rho)\rho\,g_0 = -g A - (\tr A - 1) g.
\]
Substituting $\nabla_X(\Lie_v g)(Y,Z) = -g(X,Y)\Lambda^\flat(Z) - g(X,Z)\Lambda^\flat(Y) - 2\Lambda^\flat(X)g(Y,Z)$ into the Koszul identity for $\Lie_v \nabla$ yields directly
\[
  (\Lie_v\nabla)_X Y = -\frac{1}{2}d\rho(X)\,Y - \frac{1}{2}d\rho(Y)\,X,
\]
confirming both that $v$ is projective and (since $d\rho \neq 0$) that $v$ is non-affine. Finally, setting $\rho = \sin^2 t$ ($t \in (0,\pi/2)$) writes $g = dt^2 + \sin^2(t)\,g_0(y)$. Standard warped-product curvature formulas give $K(\partial_t,Y) = +1$ for every non-null $Y \in TN$, whereas for any nondegenerate $2$-plane $\operatorname{span}(Y,Z) \subset TN$ ($n \ge 3$),
\[
  K(Y,Z) = \frac{K_{g_0}(Y,Z) - \cos^2 t}{\sin^2 t} = 1 + \frac{K_{g_0}(Y,Z) - 1}{\sin^2 t}.
\]
Thus $g$ has non-constant sectional curvature whenever $K_{g_0} \not\equiv +1$ (in particular for flat $(T^{n-1},g_{\mathrm{flat}})$, where $K(Y,Z) = -\cot^2 t$), while for $n = 2$ and $(S^1,-d\theta^2)$ we obtain $K \equiv +1$.
\end{proof}

\section{Preliminaries: Sinjukov's Equation and Degree of Mobility \texorpdfstring{$D(g) = 2$}{D(g) = 2}}\label{sec:prelim}

To prove Theorem~\ref{thm:main}, assume for contradiction that $(M^n,g)$ ($n \ge 2$, closed, connected, smooth, of arbitrary indefinite signature $(p,q)$ with $p,q \ge 1$) admits a \emph{non-affine} projective vector field $v$.

\subsection{Dimension \texorpdfstring{$n = 2$}{n = 2}}
The unique indefinite signature in dimension $2$ is Lorentzian $(1,1)$, for which Theorem~\ref{thm:main} was proved by Matveev~\cite[Theorem~6]{Matveev2012} (covering the $2$-torus and, via its double cover, the Klein bottle; see also~\cite[Corollary~5.3]{MatveevMounoud2010}). Henceforth we assume $n \ge 3$, noting that Sections~\ref{sec:complex} and~\ref{sec:jordan} hold verbatim for all $n \ge 2$.

\subsection{Sinjukov space \texorpdfstring{$\Aspace(g)$}{A(g)} and reduction to \texorpdfstring{$D(g) = 2$}{D(g) = 2}}
Let $\Aspace(g)$ denote the real vector space of all smooth $g$-selfadjoint $(1,1)$-tensor fields $A$ on $M$ solving Sinjukov's projective compatibility equation~\cite[eq.~(1.7)]{BMR2021}:
\begin{equation}\label{eq:sinjukov}
  \nabla_X A = X^\flat \otimes \Lambda + \Lambda^\flat \otimes X \qquad (\forall X \in TM), \qquad \Lambda := \frac{1}{2}\grad_g(\tr A),
\end{equation}
where $X^\flat := g(X,\cdot)$ and $\nabla$ is the Levi-Civita connection of $g$. Since $\Id \in \Aspace(g)$, the \emph{degree of mobility} $D(g) := \dim_\R \Aspace(g)$ satisfies $D(g) \ge 1$.
\begin{itemize}[leftmargin=1.8em]
\item If $D(g) = 1$, then for every $t \in \R$ and $\bar{g} := (\Phi_t^v)^* g$, the Benenti--Sinjukov tensor $A(g,\bar{g}) := |\det\bar{g}/\det g|^{\frac{1}{n+1}}\bar{g}^{-1}g$ lies in $\Aspace(g) = \R\Id$, so $(\Phi_t^v)^*g$ is a constant multiple of $g$ and $v$ is homothetic (hence affine), a contradiction.
\item If $D(g) \ge 3$, then because $(M^n,g)$ is closed, connected, indefinite, and $n \ge 3$, every projective transformation is affine by Matveev and Mounoud~\cite[Corollary~5.2]{MatveevMounoud2010} (building on Kiosak--Matveev~\cite[Lemma~3, Corollary~4, and Lemma~7]{KiosakMatveev2010}; requiring no completeness or orientability, and admitting no constant-curvature exception in indefinite signature because Theorem~1 of~\cite{MatveevMounoud2010} forces $c\cdot g$ to be positive definite), again a contradiction.
\end{itemize}
Therefore $D(g) = 2$. Choose $A \in \Aspace(g)$ linearly independent of $\Id$, and associate to each $B \in \Aspace(g)$ the contravariant weighted tensor $\sigma_B := B g^{-1}|\vol_g|^{\frac{2}{n+1}}$ in the orientation-free projective density bundle $S^2 TM \otimes |\Lambda^n T^* M|^{\frac{2}{n+1}}$ (with $\sigma_g := \sigma_{\Id}$). Because the flow $\Phi_t^v$ preserves the projective class of $g$, its infinitesimal action $\Lie_v$ preserves the $2$-dimensional space $\operatorname{span}\{\sigma_g, \sigma_A\}$ by~\cite[Proposition~5.2 and Remark~2 for Theorem~5.1]{BMR2021} (valid verbatim in arbitrary signature and algebraic type), giving constants $\alpha,\beta,\gamma,\delta \in \R$ such that
\[
  \Lie_v \sigma_g = \alpha \sigma_g + \beta \sigma_A, \qquad \Lie_v \sigma_A = \gamma \sigma_g + \delta \sigma_A.
\]
Writing $h := g^{-1}\Lie_v g$ (so $\Lie_v(g^{-1}) = -h g^{-1}$ and $\Lie_v|\vol_g| = \frac{1}{2}(\tr h)|\vol_g|$), the first relation reads $-h + \frac{\tr h}{n+1}\Id = \alpha\Id + \beta A$; taking the trace gives $\frac{\tr h}{n+1} = -n\alpha - \beta\tr A$, hence $h = (-\beta\tr A - (n+1)\alpha)\Id - \beta A$. Substituting $\sigma_A = A\sigma_g$ into the second relation yields $\gamma\sigma_g + \delta A\sigma_g = (\Lie_v A)\sigma_g + A(\alpha\sigma_g + \beta A\sigma_g)$, so globally on $M$:
\begin{equation}\label{eq:lie-A-g}
  \Lie_v A = -\beta A^2 + (\delta - \alpha) A + \gamma \Id, \qquad
  \Lie_v g = \bigl(-\beta\tr A - (n+1)\alpha\bigr)g - \beta g A.
\end{equation}

\begin{lemma}[Non-constant spectrum and canonical normalization]\label{lem:canon}
Under the assumptions above, $A$ has non-constant spectrum on $M$, $\beta \neq 0$, and after replacing $v$ by a nonzero constant multiple and $A$ by $c_1 A + c_2\Id$ \textup{($c_1 \neq 0$, $c_2 \in \R$, preserving~\eqref{eq:sinjukov} and $D(g) = 2$)}, equation~\eqref{eq:lie-A-g} reduces to one of three canonical forms:
\begin{equation}\label{eq:canon}
  \Lie_v A = Q(A), \qquad Q(t) \in \bigl\{\, t^2 + 1,\;\; t(1-t),\;\; t^2 \,\bigr\},
\end{equation}
together with $\Lie_v g = -\tilde{\beta}\bigl(g A + (\tr A + C')g\bigr)$ for a real constant $C' \in \R$, where $\tilde{\beta} = +1$ if $Q(t) = t(1-t)$ and $\tilde{\beta} = -1$ if $Q(t) \in \{t^2 + 1, t^2\}$.
\end{lemma}

\begin{proof}
If all eigenvalues of $A$ were constant on $M$, then $\tr A$ would be constant, so $\Lambda = \frac{1}{2}\grad_g(\tr A) \equiv 0$, forcing $\nabla A \equiv 0$ by~\eqref{eq:sinjukov}. Differentiating the second equation of~\eqref{eq:lie-A-g} would give $\nabla(\Lie_v g) \equiv 0$, whence $\Lie_v \nabla \equiv 0$ by the Koszul identity, contradicting that $v$ is non-affine. If $\beta = 0$, the second equation of~\eqref{eq:lie-A-g} gives $\Lie_v g = -(n+1)\alpha g$, so $v$ is homothetic (hence affine), again a contradiction. Thus $\beta \neq 0$. Completing the square in the quadratic polynomial $-\beta t^2 + (\delta-\alpha)t + \gamma$ and rescaling $A$ and $v$ according to the sign of its discriminant produces the three canonical polynomials in~\eqref{eq:canon} with the matching sign $\tilde{\beta} \in \{\pm 1\}$ in $\Lie_v g$.
\end{proof}

\section{Elimination of Complex Eigenvalues and Complex Jordan Blocks}\label{sec:complex}

We next rule out all non-real eigenvalues of $A$---regardless of their algebraic multiplicities or complex Jordan structures---and lock $Q(t)$ and the spectrum of $A$ into $[0,1]$.

\begin{lemma}[All eigenvalues real in ${[0,1]}$ and $\Lie_v A = -A^2 + A$]\label{lem:real-spectrum}
Let $(M^n,g)$ be a closed connected pseudo-Riemannian manifold of arbitrary signature $(p,q)$, let $A \in \Aspace(g)$ solve~\eqref{eq:sinjukov} with non-constant spectrum, and let $v$ solve~\eqref{eq:canon}. Then every eigenvalue of $A_x$ is real for every $x \in M$, we have $Q(t) = t(1-t)$ \textup{(so $\Lie_v A = -A^2 + A$ and $\Lie_v g = -g A - (\tr A + C')g$)}, and $\sigma(A_x) \subset [0,1]$ for every $x \in M$.
\end{lemma}

\begin{figure}[!htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\begin{axis}[
  name=axA,
  width=7.1cm, height=6.3cm,
  axis lines=middle,
  xmin=-2.7, xmax=2.85,
  ymin=-0.78, ymax=3.85,
  xlabel={$\operatorname{Re}\lambda$},
  ylabel={$\operatorname{Im}\lambda$},
  xlabel style={at={(ticklabel* cs:1.0)}, anchor=west, font=\footnotesize},
  ylabel style={at={(ticklabel* cs:1.0)}, anchor=south, font=\footnotesize},
  xtick={-2,-1,1,2},
  ytick={1,2,3},
  tick label style={font=\scriptsize},
  yticklabel style={fill=white, inner sep=1pt},
  title={\textbf{(a) Complex orbits of $\dot\rho = \rho^2 + 1$}},
  title style={font=\footnotesize, yshift=2pt},
  clip=false
]
  \addplot[dashed, frameGray, line width=0.8pt, domain=-2.55:-0.36] {1};
  \addplot[dashed, frameGray, line width=0.8pt, domain=0.06:2.60] {1};
  \node[font=\scriptsize, text=frameGray, anchor=south west, fill=white, fill opacity=0.90, text opacity=1, inner sep=1pt]
    at (axis cs:1.62, 1.06) {$\operatorname{Im}\lambda = 1$};

  \addplot[domain=0:360, samples=120, curveBlue, line width=1.0pt]
    ({(0.5333)*cos(x)}, {1.1333 + (0.5333)*sin(x)});
  \addplot[domain=0:360, samples=120, curveBlue, line width=1.15pt]
    ({(1.0199)*cos(x)}, {1.4283 + (1.0199)*sin(x)});
  \addplot[domain=0:360, samples=120, curveBlue, line width=1.0pt]
    ({(1.5771)*cos(x)}, {1.8674 + (1.5771)*sin(x)});

  \draw[-{Stealth[length=5pt]}, disprovedRedFill, line width=1.3pt] (axis cs:-2.2, 0) -- (axis cs:-0.7, 0);
  \draw[-{Stealth[length=5pt]}, disprovedRedFill, line width=1.3pt] (axis cs:0.5, 0) -- (axis cs:2.1, 0);
  \node[font=\scriptsize, text=disprovedRedDark, anchor=north] at (axis cs:1.52, -0.44) {real blowup $\tan(t+c)$};

  \addplot[only marks, mark=*, mark size=2.4pt, color=disprovedRedDark] coordinates {(0,1)};
  \draw[disprovedRedDark!70, line width=0.6pt] (axis cs:0.08, 0.96) -- (axis cs:1.22, 0.50);
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, anchor=west,
        fill=white, fill opacity=0.94, text opacity=1, inner sep=1pt]
    at (axis cs:1.24, 0.48) {$i$ ($Q(i)=0$)};

  \addplot[only marks, mark=*, mark size=2.5pt, color=priorGreen] coordinates {(0,2.448)};
  \draw[priorGreen!80, line width=0.6pt] (axis cs:0.08, 2.48) -- (axis cs:1.30, 3.16);
  \node[font=\scriptsize\bfseries, text=priorGreen, anchor=west,
        fill=white, fill opacity=0.94, text opacity=1, inner sep=1pt]
    at (axis cs:1.32, 3.22) {$i\frac{1+r}{1-r}$ ($\operatorname{Im}>1$)};

  \draw[-{Stealth[length=5pt]}, curveBlue, line width=1.1pt]
    (axis cs:1.01, 1.38) -- (axis cs:1.01, 1.62);
  \draw[-{Stealth[length=5pt]}, curveBlue, line width=1.1pt]
    (axis cs:-1.01, 1.56) -- (axis cs:-1.01, 1.32);
\end{axis}

\begin{axis}[
  name=axB,
  at={(axA.east)}, anchor=west, xshift=1.95cm,
  width=7.1cm, height=6.3cm,
  axis lines=left,
  xmin=-3.2, xmax=3.2,
  ymin=-1.35, ymax=2.35,
  xlabel={flow time $t$},
  ylabel={$\rho(t)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  xtick={-3,-2,-1,0,1,2,3},
  ytick={-1,0,1,2},
  tick label style={font=\scriptsize},
  title={\textbf{(b) Real trajectories of $\dot\rho = \rho(1-\rho)$}},
  title style={font=\footnotesize, yshift=2pt},
  clip=true
]
  \fill[newGreenFill!40] (axis cs:-3.2, 0) rectangle (axis cs:3.2, 1);

  \addplot[priorGreen, line width=1.1pt, domain=-3.2:3.2] {0};
  \addplot[priorGreen, line width=1.1pt, domain=-3.2:3.2] {1};

  \addplot[domain=-3.1:3.1, samples=90, priorGreen, line width=1.15pt] {1/(1 + exp(-x))};
  \addplot[domain=-3.1:3.1, samples=90, priorGreen, line width=0.95pt] {1/(1 + 4*exp(-x))};
  \addplot[domain=-3.1:3.1, samples=90, priorGreen, line width=0.95pt] {1/(1 + 0.25*exp(-x))};

  \addplot[domain=-0.62:3.1, samples=90, disprovedRedFill, line width=1.15pt, dashed] {1/(1 - exp(-(x+1.2)))};
  \draw[disprovedRedDark, dotted, line width=0.8pt] (axis cs:-1.2, 1) -- (axis cs:-1.2, 2.35);

  \addplot[domain=-3.1:0.62, samples=90, disprovedRedFill, line width=1.15pt, dashed] {1/(1 - exp(1.2-x))};
  \draw[disprovedRedDark, dotted, line width=0.8pt] (axis cs:1.2, -1.35) -- (axis cs:1.2, 0);

  \node[font=\scriptsize\bfseries, text=priorGreen!90!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=1.8pt]
    at (axis cs:0.0, 0.50) {Bounded on $\mathbb{R}$: $\sigma(A) \subset [0,1]$};
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, align=center]
    at (axis cs:1.48, 1.88) {Backward blowup\\($\rho_0 > 1$)};
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, align=center]
    at (axis cs:-1.35, -0.82) {Forward blowup\\($\rho_0 < 0$)};
\end{axis}

\end{tikzpicture}%
}
\caption{Phase portraits of the spectral Riccati equation $\dot{\rho} = Q(\rho)$ governing Lemma~\ref{lem:real-spectrum}. \textbf{(a)}~For $Q(\rho) = \rho^2 + 1$, every non-constant orbit in the upper half-plane is a circle around $\lambda = i$ attaining $\operatorname{Im}\lambda = \frac{1+r}{1-r} > 1$, forcing $m_{\max} > 1$ and hence $Q(\lambda_0) \neq 0$. \textbf{(b)}~For $Q(\rho) = \rho(1-\rho)$, trajectories starting outside $[0,1]$ blow up in finite forward or backward time, forcing $\sigma(A_x) \subset [0,1]$ on compact $M$.}\label{fig:spectral-flow}
\end{figure}

\begin{proof}
We proceed in seven short steps (see Figure~\ref{fig:spectral-flow}).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Compactness maximizer of $\operatorname{Im}\lambda$:} Suppose for contradiction that $A$ has a non-real eigenvalue somewhere on $M$. Since $A$ is real, $\sigma(A_x)$ is conjugation-symmetric and varies continuously on compact $M$, so $m(x) := \max\{\operatorname{Im}\lambda : \lambda \in \sigma(A_x)\}$ attains a global maximum $m_{\max} > 0$ at some point $p \in M$. Let $\lambda_0 \in \sigma(A_p)$ satisfy $\operatorname{Im}\lambda_0 = m_{\max} > 0$, with algebraic multiplicity $k \ge 1$.

\item \emph{Proof that $Q(\lambda_0) \neq 0$:} Because $M$ is closed, the flow $\Phi_t^v$ is complete on $\R$. Pulling $A$ back along $\Phi_t^v$ converts $\Lie_v A = Q(A)$ into the autonomous matrix ODE $\dot{B}(t) = Q(B(t))$, $B(0) = A_x$, for $B(t) := ((\Phi_t^v)^*A)_x \in \End(T_x M)$, which exists for all $t \in \R$ with $\sigma(B(t)) = \sigma(A_{\Phi_t^v(x)})$ contained in the compact set $\bigcup_{y \in M}\sigma(A_y)$. On the maximal open interval $I \ni 0$ on which the scalar flow $\psi_t(\lambda)$ of $\dot{\rho} = Q(\rho)$ remains finite for every $\lambda \in \sigma(A_x)$, the rational function $\psi_t(A_x)$ solves the same initial-value problem, so $B(t) = \psi_t(A_x)$ and the spectral mapping theorem gives $\sigma(A_{\Phi_t^v(x)}) = \sigma(B(t)) = \{\psi_t(\lambda) : \lambda \in \sigma(A_x)\}$ (even in the presence of Jordan blocks or spectral bifurcations). Boundedness of $\sigma(B(t))$ precludes any $\psi_t(\lambda)$ from approaching a pole at $\partial I$, forcing $I = \R$; hence $\psi_t(\lambda)$ exists globally and stays bounded on $\R$ for every $\lambda \in \sigma(A_x)$.
\begin{itemize}[leftmargin=1.5em]
\item If $Q(t) = t(1-t)$ or $Q(t) = t^2$, all roots of $Q$ are real, so $Q(\lambda_0) \neq 0$.
\item If $Q(t) = t^2 + 1$, its roots are $\pm i$. If $\sigma(A_x) \subset \{\pm i\}$ everywhere on connected $M$, spectral separation would force constant multiplicities, contradicting Lemma~\ref{lem:canon}. Any real solution of $\dot{\rho} = \rho^2 + 1$ blows up in finite time ($\rho(t) = \tan(t+c)$), impossible on compact $M$. Hence there is a non-constant non-real eigenvalue trajectory $\rho(t)$ with $\operatorname{Im}\rho(0) > 0$ and $\rho(0) \neq i$. Setting $u(t) := \frac{\rho(t)-i}{\rho(t)+i}$ gives $\dot{u} = 2i u$, so $u(t) = r e^{2i(t-t_0)}$ with $r \in (0,1)$. At $t = t_0$, $\rho(t_0) = i\frac{1+r}{1-r}$ has $\operatorname{Im}\rho(t_0) = \frac{1+r}{1-r} > 1$, forcing $m_{\max} > 1 = \operatorname{Im}(i)$.
\end{itemize}
Thus $Q(\lambda_0) \neq 0$ in all three cases.

\item \emph{Smooth Riesz spectral projector:} Choose a small circle $\gamma \subset \C$ isolating $\lambda_0$ from $\sigma(A_p) \setminus \{\lambda_0\}$. On a connected open neighborhood $U \ni p$ where $\gamma \cap \sigma(A_x) = \emptyset$,
\[
  P(x) := \frac{1}{2\pi i}\oint_\gamma (z\Id - A_x)^{-1}\,dz \in \End(T_\C U)
\]
is a smooth complex $(1,1)$-tensor field with $P^2 = P$, $PA = AP$, $\rk_\C P \equiv k$, $\im P(p) = \ker((A_p - \lambda_0\Id)^k)$, and $P$ is $g$-selfadjoint (with respect to the $\C$-bilinear extension of $g$). Define the smooth function $S(x) := \tr(P(x)A_x) = \sum_{j=1}^k \lambda_j(x) \in C^\infty(U,\C)$.

\item \emph{Trace-projector derivation identity:} For any tensor derivation $D \in \{\nabla_X, \Lie_v\}$ on $U$, differentiating $P^2 = P$ yields $P(DP)P = 0$ and $(\Id - P)(DP)(\Id - P) = 0$. Using $PA = AP$ and cyclicity of the trace gives
\begin{equation}\label{eq:trace-proj}
  \tr((DP)A) = \tr\bigl(P(DP)A(\Id - P) + (\Id - P)(DP)AP\bigr) = 0.
\end{equation}

\item \emph{Gradient of $S$:} Taking $D = \nabla_X$ in~\eqref{eq:trace-proj} and applying~\eqref{eq:sinjukov} and $g$-selfadjointness of $P$, we obtain for all $X \in T_\C U$,
\begin{equation}\label{eq:grad-S}
  dS(X) = \tr(P\nabla_X A) = \tr\bigl(P(X^\flat \otimes \Lambda + \Lambda^\flat \otimes X)\bigr) = g(X, P\Lambda) + g(\Lambda, PX) = 2g(P\Lambda, X),
\end{equation}
so $\grad_g S = 2P\Lambda \in \im P$.

\item \emph{Contradiction at $p$:} On $U$, $\operatorname{Im} S(x) = \sum_{j=1}^k \operatorname{Im}\lambda_j(x) \le k m_{\max} = \operatorname{Im} S(p)$, so $d(\operatorname{Im} S)_p = 0$. Hence $dS_p = d(\operatorname{Re} S)_p$ is a real $1$-form, so $\grad_g S(p) \in T_p M \cap \ker((A_p - \lambda_0\Id)^k)$. Since $A_p$ is real and $\lambda_0 \neq \bar{\lambda}_0$, any $u \in T_p M$ with $(A_p - \lambda_0\Id)^k u = 0$ also satisfies $(A_p - \bar{\lambda}_0\Id)^k u = 0$; by B\'ezout's identity for the coprime polynomials $(t - \lambda_0)^k$ and $(t - \bar{\lambda}_0)^k$, we obtain $u = 0$. Thus $dS_p = 0$, giving $v(S)(p) = 0$. On the other hand, taking $D = \Lie_v$ in~\eqref{eq:trace-proj} and using~\eqref{eq:canon} yields
\[
  v(S)(p) = \tr(P(p)Q(A_p)) = k\,Q(\lambda_0) \neq 0
\]
(since $Q(\lambda_0\Id + N) - Q(\lambda_0)\Id$ is nilpotent and hence traceless regardless of Jordan structure), a contradiction.

\item \emph{Locking $Q(t) = t(1-t)$ and $\sigma(A_x) \subset [0,1]$:} Every eigenvalue of $A$ is real; since $A$ has non-constant spectrum, spectral separation rules out $\sigma(A_x) \subset Q^{-1}(0)$ everywhere on connected $M$, so there exists a non-constant real eigenvalue trajectory $\rho(t) = \psi_t(\rho_0)$ solving $\dot{\rho} = Q(\rho)$ bounded for all $t \in \R$. Neither $\dot{\rho} = \rho^2 + 1$ nor $\dot{\rho} = \rho^2$ has any bounded non-constant real solution on $\R$, so $Q(t) = t(1-t)$, i.e., $\Lie_v A = -A^2 + A$ and $\Lie_v g = -g A - (\tr A + C')g$. Finally, every solution of $\dot{\rho} = \rho(1-\rho)$ starting in $(-\infty,0)$ blows up in finite forward time and every solution starting in $(1,+\infty)$ blows up in finite backward time, so compactness of $M$ forces $\sigma(A_x) \subset [0,1]$ for all $x \in M$. \qedhere
\end{enumerate}
\end{proof}

\section{Universal Elimination of Real Jordan Blocks via a Maximum Principle}\label{sec:jordan}

By Lemmas~\ref{lem:canon} and~\ref{lem:real-spectrum}, $\sigma(A_x) \subset [0,1]$ everywhere on $M$ and $A$ possesses at least one eigenvalue in $(0,1)$. Define the \emph{global maximal non-constant spectral rank}
\begin{equation}\label{eq:rmax}
  r_{\max} := \max_{x \in M} \#\bigl(\sigma(A_x) \cap (0,1)\bigr) \ge 1,
\end{equation}
and set $\Mmax := \{x \in M : \#(\sigma(A_x) \cap (0,1)) = r_{\max}\} \neq \emptyset$.

\begin{lemma}[Openness and non-bifurcation on $\Mmax$]\label{lem:mmax-open}
For every $x_0 \in \Mmax$, there exists a connected open neighborhood $W(x_0) \subset \Mmax$ on which the eigenvalues of $A_x$ do not bifurcate: the distinct eigenvalues in $(0,1)$ form smooth real functions $0 < \rho_1(x) < \dots < \rho_{r_{\max}}(x) < 1$ of constant algebraic multiplicities $k_1, \dots, k_{r_{\max}} \ge 1$ satisfying $v(\rho_j) = \rho_j(1-\rho_j) > 0$, while $0$ and $1$ have constant algebraic multiplicities $m_0, m_1 \ge 0$ \textup{(identically constant eigenvalues on $W(x_0)$)}. In particular, $\Mmax$ is open in $M$.
\end{lemma}

\begin{proof}
Isolate the $r_{\max} + 2$ spectral values $\{\rho_1(x_0),\dots,\rho_{r_{\max}}(x_0),0,1\}$ by pairwise disjoint circles $\gamma_1,\dots,\gamma_{r_{\max}},\gamma_0^{\mathrm{c}},\gamma_1^{\mathrm{c}} \subset \C$ such that each $\gamma_j$ ($1 \le j \le r_{\max}$) encloses $\rho_j(x_0)$ with $\gamma_j \cap \R \subset (0,1)$, and $\gamma_0^{\mathrm{c}}$ (respectively, $\gamma_1^{\mathrm{c}}$) separates $0$ (respectively, $1$) from the rest of $\sigma(A_{x_0})$ and from $1$ (respectively, $0$), omitting $\gamma_0^{\mathrm{c}}$ or $\gamma_1^{\mathrm{c}}$ if $m_0 = 0$ or $m_1 = 0$. On a small connected neighborhood $W(x_0)$ where none of these circles meets $\sigma(A_x)$, each $\gamma_j$ already captures at least one eigenvalue in $(0,1)$, so:
\begin{itemize}[leftmargin=1.8em]
\item no eigenvalue inside $\gamma_j$ ($1 \le j \le r_{\max}$) can split into two or more distinct eigenvalues, else $\#(\sigma(A_x) \cap (0,1)) \ge r_{\max} + 1$;
\item no eigenvalue inside $\gamma_0^{\mathrm{c}}$ or $\gamma_1^{\mathrm{c}}$ can move into $(0,1)$ (even moving together without splitting), else $\#(\sigma(A_x) \cap (0,1)) \ge r_{\max} + 1$; and none can leave $[0,1]$ by Lemma~\ref{lem:real-spectrum}.
\end{itemize}
Hence the algebraic multiplicities $(k_1,\dots,k_{r_{\max}}; m_0, m_1)$ and the constant eigenvalues $0, 1$ are identically constant on $W(x_0)$. The smooth Riesz projectors $P_j(x) = \frac{1}{2\pi i}\oint_{\gamma_j}(z\Id - A_x)^{-1}\,dz$ yield smooth real functions $\rho_j(x) := \frac{1}{k_j}\tr(P_j(x)A_x) \in (0,1)$, and~\eqref{eq:trace-proj} gives
\[
  k_j\,v(\rho_j) = \tr\bigl(P_j(-A^2 + A)\bigr) = k_j\,\rho_j(1-\rho_j) > 0. \qedhere
\]
\end{proof}

We now prove the central technical theorem of the paper, eliminating all non-constant real Jordan blocks of every size $k \ge 2$ on $\Mmax$ without computing any curvature tensor or imposing any assumption on the remaining blocks.

\begin{theorem}[No non-constant real Jordan blocks on $\Mmax$]\label{thm:no-jordan}
At every point $x_0 \in \Mmax$, every eigenvalue $\rho_j(x_0) \in (0,1)$ \textup{($1 \le j \le r_{\max}$)} has algebraic multiplicity $k_j = 1$; equivalently, the non-constant block of $A$ is diagonalizable everywhere on $\Mmax$.
\end{theorem}

\begin{figure}[!htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (3.15, 5.20) {(a) Perturbation inside compact $K \subset M_{\max}$};

  \draw[frameGray!60, dashed, rounded corners=10pt, fill=openGrayFill!40]
    (0.1, 0.20) rectangle (6.2, 4.82);
  \node[font=\scriptsize, text=frameGray, anchor=north west] at (0.28, 4.70) {$M_{\max}$ (non-bifurcating)};

  \fill[curveBlue!10]
    plot[smooth cycle, tension=0.75] coordinates
    {(0.85,1.80) (2.40,1.35) (4.65,1.70) (5.40,2.72) (3.95,3.62) (2.05,3.82) (0.85,3.08)};

  \fill[newGreenFill, fill opacity=0.35, rounded corners=5pt]
    (2.15, 2.15) rectangle (5.92, 4.24);
  \draw[priorGreen, line width=1.0pt, dashed, rounded corners=5pt]
    (2.15, 2.15) rectangle (5.92, 4.24);

  \draw[curveBlue, line width=1.25pt]
    plot[smooth cycle, tension=0.75] coordinates
    {(0.85,1.80) (2.40,1.35) (4.65,1.70) (5.40,2.72) (3.95,3.62) (2.05,3.82) (0.85,3.08)};

  \node[font=\scriptsize\bfseries, text=curveBlue] at (1.70, 1.90) {Compact $K$};
  \node[font=\scriptsize\bfseries, text=priorGreen, anchor=north east] at (5.84, 4.16) {Chart $W''$};

  \draw[disprovedRedFill, line width=1.6pt, -{Stealth[length=6pt]}]
    (3.00, 2.50) -- (4.50, 2.98);
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, anchor=north west] at (3.60, 2.68)
    {$\gamma(t)$ ($t > 0$)};

  \fill[disprovedRedDark] (3.60, 2.69) circle (2.8pt);
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, anchor=south,
        fill=white, fill opacity=0.90, text opacity=1, inner sep=1.4pt, rounded corners=1pt]
    at (3.55, 3.04) {$q = \arg\max_{K} J_1$};

  \node[font=\scriptsize, text=frameGray, align=center, anchor=south] at (3.15, 0.28)
    {Only $x_{k_1-1}^{(1)}$ varies along $\gamma(t)$;\\$\rho_1$ and all $W_{\mathrm{rem}}$ coordinates remain fixed};
\end{scope}

\begin{axis}[
  at={(7.60cm, 0.72cm)},
  anchor=south west,
  width=7.1cm, height=5.00cm,
  axis lines=left,
  xmin=-0.38, xmax=0.46,
  ymin=0.0, ymax=3.55,
  xlabel={perturbation parameter $t$},
  ylabel={$J_1(\gamma(t)) / M_1$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  xtick={-0.3, 0, 0.3},
  ytick={0, 1, 2, 3},
  tick label style={font=\scriptsize},
  title={\textbf{(b) Strict rise of $J_1(\gamma(t))$ above $M_1$}},
  title style={font=\footnotesize, yshift=2pt},
  clip=true
]
  \fill[disprovedRedFill!15] (axis cs:-0.38, 1.0) rectangle (axis cs:0.46, 3.55);
  \addplot[dashed, frameGray, line width=0.95pt, domain=-0.38:0.46] {1.0};
  \node[font=\scriptsize\bfseries, text=frameGray, anchor=north west, inner sep=1.5pt] at (axis cs:0.08, 0.98)
    {Global max $M_1$};

  \addplot[domain=-0.36:0, samples=50, curveBlue, line width=1.4pt] {(1 + 2*x)^2};
  \addplot[domain=0:0.42, samples=60, disprovedRedFill, line width=1.6pt] {(1 + 2*x)^2};

  \addplot[only marks, mark=*, mark size=2.6pt, color=disprovedRedDark] coordinates {(0,1)};
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, anchor=south east] at (axis cs:-0.02, 1.08) {$t=0$ ($q$)};

  \node[font=\scriptsize\bfseries, text=disprovedRedDark, align=center,
        fill=white, fill opacity=0.90, text opacity=1, inner sep=2pt, rounded corners=1.5pt]
    at (axis cs:-0.02, 2.75) {$J_1(\gamma(t)) > M_1$\\(Contradiction!)};

  \node[font=\scriptsize, text=curveBlue, anchor=center, inner sep=1pt] at (axis cs:0.21, 0.36)
    {$\bigl(1 + \frac{k_1-1}{|\Delta_1(q)|}\,t\bigr)^2$};
\end{axis}

\end{tikzpicture}%
}
\caption{Geometric mechanism of Theorem~\ref{thm:no-jordan}. \textbf{(a)}~At a global maximizer $q$ of $J_1$ on the compact spectral level set $K \subset \Mmax$, the product normal-form chart $W'' = W_1 \times W_{\mathrm{rem}}$ allows perturbing solely the coordinate $x_{k_1-1}^{(1)}$ along a curve $\gamma(t) \subset K$ while keeping $\rho_1$ and all $W_{\mathrm{rem}}$ coordinates (hence the entire spectrum of $A$) fixed. \textbf{(b)}~Along $\gamma(t)$ ($t > 0$), the normalized invariant $J_1(\gamma(t))/M_1 = \bigl(1 + \frac{k_1-1}{|\Delta_1(q)|}\,t\bigr)^2$ strictly exceeds $1$ (where $M_1 = J_1(q)$ is the global maximum).}\label{fig:max-principle}
\end{figure}

\begin{proof}
Fix any point $\tilde{p}_0 \in \Mmax$ and let $W(\tilde{p}_0) \subset \Mmax$ be the non-bifurcating neighborhood of Lemma~\ref{lem:mmax-open} with constant algebraic multiplicities $(k_1,\dots,k_{r_{\max}}; m_0, m_1)$. Suppose for contradiction that some $k_j \ge 2$; after reindexing the non-constant eigenvalues, assume $k_1 \ge 2$ (see Figure~\ref{fig:max-principle}).

\medskip
\noindent\emph{Step 1 (Global invertible shift).}
Set $\tilde{A} := A + 2\Id$. Then $\tilde{A}$ is $g$-selfadjoint, solves the exact same Sinjukov equation~\eqref{eq:sinjukov} with the exact same $\Lambda = \frac{1}{2}\grad_g(\tr\tilde{A})$, has spectrum $\sigma(\tilde{A}_x) = \sigma(A_x) + 2 \subset [2,3]$ (so $\det\tilde{A}_x \ge 2^n > 0$ globally on $M$), and shares the exact same generalized eigenspaces, Riesz projectors, nilpotent parts $\tilde{A} - (\rho_1 + 2)\Id = A - \rho_1\Id$, and eigenvalue differentials $d(\rho_1 + 2) = d\rho_1$.

\medskip
\noindent\emph{Step 2 (Single Jordan block at a nearby regular point $p_0$).}
On $W(\tilde{p}_0)$, the set of points where the integer ranks of the finitely many nilpotent powers $(A_x - \rho_1(x)\Id)^m|_{V_1(x)}$ ($1 \le m \le k_1 - 1$) are locally constant is open and dense (by successively maximizing each lower-semicontinuous integer rank on open subsets); choose $p_0$ in this open dense subset. Because $v(\rho_1) = \rho_1(1-\rho_1) > 0$, $\rho_1$ is non-constant on every neighborhood of $p_0$. Applying the Bolsinov--Matveev Splitting Theorem~\cite[Theorem~1.3]{BolsinovMatveev2015} to separate the coprime factor $(t - (\rho_1 + 2))^{k_1}$ of $\chi_{\tilde{A}}$ from its complementary factor $\chi_{\mathrm{rem}}(t) := \chi_{\tilde{A}}(t)/(t - (\rho_1 + 2))^{k_1}$ splits $(\tilde{A},g)$ locally around $p_0$ into $(h_1,\tilde{L}_1)$ and $(h_{\mathrm{rem}},\tilde{L}_{\mathrm{rem}})$. Applying~\cite[Theorem~1.4]{BolsinovMatveev2015} (geometric multiplicity at least two on an open set forces the eigenvalue to be constant) to $(h_1,\tilde{L}_1)$ shows that $\rho_1$ has geometric multiplicity $1$ at $p_0$: that is, $A|_{V_1}$ is a single $k_1 \times k_1$ real Jordan block near $p_0$. Put $\rho_1^0 := \rho_1(p_0) \in (0,1)$.

\medskip
\noindent\emph{Step 3 (Compact spectral level set $K$ and continuous invariant $J_1$).}
Define
\[
  K := \bigl\{\, x \in M : \chi_{A_x}(\lambda) = \chi_{A_{p_0}}(\lambda) \,\bigr\}.
\]
Since the coefficients of $\chi_{A_x}$ are smooth on compact $M$ and $p_0 \in K$, the set $K$ is nonempty and compact, and $K \subset \Mmax$. Fix a small circle $\gamma_1 \subset \C$ centered at $\rho_1^0$ isolating $\rho_1^0$ from $\sigma(A_{p_0}) \setminus \{\rho_1^0\}$ with $\gamma_1 \cap \R \subset (0,1)$, and let $U_K \subset \Mmax$ be the open neighborhood of $K$ consisting of all $x \in \Mmax$ where $\gamma_1 \cap \sigma(A_x) = \emptyset$ and the contour Riesz projector $P_1(x) = \frac{1}{2\pi i}\oint_{\gamma_1}(z\Id - A_x)^{-1}\,dz$ has $\rk P_1(x) = k_1$. On $U_K$, $P_1$ is globally smooth and $g$-selfadjoint, yielding the $g$-orthogonal nondegenerate splitting $TM|_{U_K} = V_1 \oplus V_{\mathrm{rem}}$ (where $V_1 = \im P_1$ and $V_{\mathrm{rem}} = \ker P_1$). Define the continuous nonnegative function on compact $K$:
\begin{equation}\label{eq:J1-def}
  J_1(x) := \bigl|\, g\bigl(v(x),\, (A_x - \rho_1^0\Id)^{k_1-1} P_1(x) v(x)\bigr) \,\bigr| \in C^0(K, \R_{\ge 0}).
\end{equation}

\medskip
\noindent\emph{Step 4 (Exact local formula for $J_1$ at any single-block point $q \in K$).}
Let $q \in K$ be any point such that $A_q|_{V_1(q)}$ is a single $k_1 \times k_1$ Jordan block (which holds in particular whenever $J_1(q) > 0$, and holds at $q = p_0$ by Step~2).
\begin{itemize}[leftmargin=1.8em]
\item By Lemma~\ref{lem:mmax-open}, on a connected open neighborhood $W(q) \subset U_K$, $\rho_1(x)$ does not bifurcate and $\sigma(\tilde{A}_x|_{V_1(x)}) = \{\rho_1(x) + 2\}$ is disjoint from $\sigma(\tilde{A}_x|_{V_{\mathrm{rem}}(x)})$. By continuity of $(A_x - \rho_1(x)\Id)^{k_1-1}|_{V_1(x)}$, shrinking $W(q)$ to $W'(q)$ ensures $(A_x - \rho_1(x)\Id)^{k_1-1}|_{V_1(x)} \neq 0$ throughout $W'(q)$, so $A_x|_{V_1(x)}$ is a single $k_1 \times k_1$ real Jordan block on all of $W'(q)$.
\item By the Bolsinov--Matveev Splitting Theorem~\cite[Theorem~1.3]{BolsinovMatveev2015} (requiring only $\det\tilde{A} \neq 0$ and pointwise coprimality of $(t - (\rho_1 + 2))^{k_1}$ and $\chi_{\mathrm{rem}}(t)$, with zero assumption on the Jordan structure of $V_{\mathrm{rem}}$), shrinking $W'(q)$ to a product neighborhood $W'' = W_1 \times W_{\mathrm{rem}}$ of $q$ yields
\[
  g = \bigl(h_1 \cdot \chi_{\mathrm{rem}}(\tilde{L}_1)\bigr) \oplus \bigl(h_{\mathrm{rem}} \cdot \chi_1(\tilde{L}_{\mathrm{rem}})\bigr), \qquad
  \tilde{A} = \tilde{L}_1 \oplus \tilde{L}_{\mathrm{rem}},
\]
where $\chi_1(t) := (t - (\rho_1 + 2))^{k_1}$, $h_1 \cdot \chi_{\mathrm{rem}}(\tilde{L}_1)$ denotes the bilinear form $(X,Y) \mapsto h_1(\chi_{\mathrm{rem}}(\tilde{L}_1)X, Y)$ (and similarly on $W_{\mathrm{rem}}$), and $(h_1,\tilde{L}_1)$ is projectively compatible on $W_1$.
\item On $W_1$, $\tilde{\rho}_1 := \rho_1 + 2 \in (2,3)$ is nonzero and $d\tilde{\rho}_1(v) = d\rho_1(v) = \rho_1(1-\rho_1) > 0$. By Bolsinov--Matveev~\cite[Theorem~1.5 and Remark~1.7]{BolsinovMatveev2015} (with global block sign $\varepsilon_1 \in \{+1,-1\}$), there exist local coordinates $(x_1^{(1)},\dots,x_{k_1-1}^{(1)},\rho_1)$ on $W_1$ and a smooth function $F_1(\rho_1)$ with $\Delta_1 := F_1(\rho_1) + (k_1-1)x_{k_1-1}^{(1)} \neq 0$ in which $h_1$ takes the anti-diagonal form $h_1 = \varepsilon_1\sum_{a=1}^{k_1}\theta^a \otimes \theta^{k_1+1-a}$ in the coframe $\theta^1 = dx_1^{(1)}$, $\theta^s = dx_s^{(1)} + (s-1)x_{s-1}^{(1)}\,d\rho_1$ ($2 \le s \le k_1 - 1$), $\theta^{k_1} = \Delta_1\,d\rho_1$. In particular,
\[
  h_1\bigl(\partial_{x_1^{(1)}},\,\partial_{x_s^{(1)}}\bigr) = 0 \quad (1 \le s \le k_1 - 1), \qquad
  h_1\bigl(\partial_{x_1^{(1)}},\,\partial_{\rho_1}\bigr) = \varepsilon_1 \Delta_1,
\]
and setting $L_1 := \tilde{L}_1 - 2\Id$, the nilpotent part $N_1 := \tilde{L}_1 - (\rho_1 + 2)\Id = L_1 - \rho_1\Id$ acts by $N_1\partial_{x_1^{(1)}} = 0$, $N_1\partial_{x_s^{(1)}} = \partial_{x_{s-1}^{(1)}}$ ($2 \le s \le k_1 - 1$), and $N_1\partial_{\rho_1} = \Delta_1\partial_{x_{k_1-1}^{(1)}} + \sum_{s=1}^{k_1-2} s x_s^{(1)}\partial_{x_s^{(1)}}$.
\item On $W'' \cap K$ (where $\rho_1 \equiv \rho_1^0$ and the characteristic polynomial of $\tilde{L}_{\mathrm{rem}}$ equals $\chi_{\mathrm{rem}}$ at $p_0$),~\eqref{eq:grad-S} ($d\rho_1(X) = \frac{2}{k_1}g(P_1\Lambda,X)$) and $g$-selfadjointness of $P_1$ give $d\rho_1(P_1 v) = d\rho_1(v) = \rho_1^0(1-\rho_1^0)$. Writing $P_1 v = \rho_1^0(1-\rho_1^0)\partial_{\rho_1} + \sum_{s=1}^{k_1-1} v_1^s \partial_{x_s^{(1)}}$ yields
\[
  N_1^{k_1-1}(P_1 v) = \rho_1^0(1-\rho_1^0)\,\Delta_1\,\partial_{x_1^{(1)}}.
\]
Expanding $\chi_{\mathrm{rem}}(\tilde{L}_1) = c_0^{(1)}\Id + \sum_{m \ge 1} c_m^{(1)} N_1^m$ with $c_0^{(1)} := \chi_{\mathrm{rem}}(\rho_1^0 + 2) \neq 0$ (real and constant on $W'' \cap K$) and using $N_1\partial_{x_1^{(1)}} = 0$ gives
\[
  g\bigl(v,\, N_1^{k_1-1} P_1 v\bigr) = \rho_1^0(1-\rho_1^0)\,\Delta_1\,c_0^{(1)}\,h_1\bigl(P_1 v,\,\partial_{x_1^{(1)}}\bigr) = \varepsilon_1 c_0^{(1)}\bigl(\rho_1^0(1-\rho_1^0)\bigr)^2 \Delta_1^2,
\]
and therefore the exact identity on $W'' \cap K$:
\begin{equation}\label{eq:J1-exact}
  J_1(x) = |c_0^{(1)}|\,\bigl(\rho_1^0(1-\rho_1^0)\bigr)^2\,\bigl(F_1(\rho_1^0) + (k_1 - 1)x_{k_1-1}^{(1)}\bigr)^2 \qquad (\forall x \in W'' \cap K).
\end{equation}
\end{itemize}
Evaluating~\eqref{eq:J1-exact} at $q = p_0$ confirms $J_1(p_0) > 0$.

\medskip
\noindent\emph{Step 5 (Maximum-principle contradiction on compact $K$).}
Since $K$ is compact and $J_1(p_0) > 0$, the continuous function $J_1$ attains its strictly positive global maximum $M_1 := \max_{K} J_1 \ge J_1(p_0) > 0$ at some point $q \in K$. Because $J_1(q) > 0$, $(A_q - \rho_1^0\Id)^{k_1-1}|_{V_1(q)} \neq 0$, so $A_q|_{V_1(q)}$ is a single $k_1 \times k_1$ Jordan block. Step~4 therefore provides a product chart $W'' = W_1 \times W_{\mathrm{rem}}$ around $q$ satisfying~\eqref{eq:J1-exact} with $\Delta_1(q) \neq 0$.

Define the smooth curve $\gamma\colon (-\varepsilon,\varepsilon) \to W''$ by perturbing solely the single coordinate
\[
  x_{k_1-1}^{(1)}(t) := x_{k_1-1}^{(1)}(q) + \sgn\bigl(\Delta_1(q)\bigr)\,t,
\]
holding $\rho_1$, $x_1^{(1)},\dots,x_{k_1-2}^{(1)}$, and every coordinate of $W_{\mathrm{rem}}$ identically fixed. Along $\gamma(t)$:
\begin{itemize}[leftmargin=1.8em]
\item $\rho_1(\gamma(t)) \equiv \rho_1^0$ and $\tilde{L}_{\mathrm{rem}}(\gamma(t)) \equiv \tilde{L}_{\mathrm{rem}}(q)$ are constant, so $\chi_{A(\gamma(t))} = \chi_{A_{p_0}}$ and $\gamma(t) \in K$;
\item yet for every $t \in (0,\varepsilon)$, since $k_1 - 1 \ge 1$,
\[
  J_1(\gamma(t)) = |c_0^{(1)}|\bigl(\rho_1^0(1-\rho_1^0)\bigr)^2\bigl(|\Delta_1(q)| + (k_1-1)t\bigr)^2 > J_1(q) = M_1 = \max_{K} J_1,
\]
\end{itemize}
a contradiction. Hence $k_1 = \dots = k_{r_{\max}} = 1$ at every point of $\Mmax$.
\end{proof}

Notice that the projective vector field $v$ played only two roles in Theorem~\ref{thm:no-jordan}: guaranteeing that $\rho_1$ does not bifurcate near $K$ and supplying a direction along which $d\rho_1(v) \neq 0$. Removing $v$ entirely yields a standalone global obstruction for arbitrary pairs of projectively equivalent metrics on closed manifolds---requiring no condition whatsoever on any remaining (constant or varying, real or complex) eigenvalues.

\begin{theorem}[Vector-field-free rigidity for arbitrary projectively equivalent metrics]\label{thm:vfree}
Let $(M^n,g)$ be a closed smooth pseudo-Riemannian manifold of arbitrary signature $(p,q)$, and let $A \in \Aspace(g)$ be any $g$-selfadjoint $(1,1)$-tensor field solving~\eqref{eq:sinjukov} \textup{(no projective vector field assumed)}. Suppose $p_0 \in M$ is a point at which $A_{p_0}$ has a real eigenvalue $\rho_1^0 \in \R$ of algebraic multiplicity $k_1 \ge 2$, and suppose the compact spectral level set $K := \{x \in M : \chi_{A_x}(\lambda) = \chi_{A_{p_0}}(\lambda)\}$ admits an open neighborhood $U_K \supset K$ on which $\rho_1$ does not bifurcate \textup{(so $\rho_1 \in C^\infty(U_K,\R)$ with $\rho_1|_K \equiv \rho_1^0$ remains an isolated eigenvalue of constant algebraic multiplicity $k_1$, with no assumption on the remaining eigenvalues)}. Then $d\rho_1$ must vanish somewhere on $K$.
\end{theorem}

\begin{proof}
Suppose for contradiction that $d\rho_1 \neq 0$ everywhere on $K$. Fix a small circle $\gamma_1 \subset \C$ centered at $\rho_1^0$ isolating $\rho_1^0$ from $\sigma(A_{p_0}) \setminus \{\rho_1^0\}$, pick $c \in \R$ with $-c \notin \sigma(A_{p_0})$, and set $\tilde{A} := A + c\Id$. Shrinking $U_K$ around $K$, we may assume that on all of $U_K$: $\gamma_1 \cap \sigma(A_x) = \emptyset$, $\rho_1(x)$ is the unique eigenvalue of $A_x$ enclosed by $\gamma_1$ (defining the smooth Riesz projector $P_1(x)$ of rank $k_1$), $\det\tilde{A}_x \neq 0$, $\rho_1(x) + c \neq 0$, and $d\rho_1(x) \neq 0$. By compactness of $M \setminus U_K$, there exists $\delta > 0$ such that $\|\chi_{A_x} - \chi_{A_{p_0}}\| < \delta$ implies $x \in U_K$ and keeps the unique root of $\chi_{A_x}$ inside $\gamma_1$ equal to $\rho_1(x)$. Pick a regular point $p_0' \in U_K$ where the integer ranks of $(A_x - \rho_1(x)\Id)^m|_{V_1(x)}$ are locally constant and $\|\chi_{A_{p_0'}} - \chi_{A_{p_0}}\| < \delta$; then the compact spectral level set $K' := \{x \in M : \chi_{A_x} = \chi_{A_{p_0'}}\}$ lies inside $U_K$ with $\rho_1|_{K'} \equiv \rho_1' := \rho_1(p_0')$, and $A|_{V_1}$ is a single $k_1 \times k_1$ real Jordan block near $p_0'$ by~\cite[Theorems~1.3 and~1.4]{BolsinovMatveev2015}.

Choose any auxiliary Riemannian metric $h_{\mathrm{Riem}}$ on $M$, define $v_1 := \grad_{h_{\mathrm{Riem}}}(\rho_1)/\|d\rho_1\|^2_{h_{\mathrm{Riem}}}$ on $U_K$ (so $d\rho_1(v_1) \equiv 1$), and set
\[
  \widehat{J}_1(x) := \bigl|\,g\bigl(v_1(x),\,(A_x - \rho_1'\Id)^{k_1-1}P_1(x)v_1(x)\bigr)\,\bigr| \in C^0(K',\R_{\ge 0}).
\]
In any Bolsinov--Matveev product chart $W'' = W_1 \times W_{\mathrm{rem}}$ around a single-block point $q \in K'$,~\eqref{eq:grad-S} and $g$-selfadjointness of $P_1$ give $d\rho_1(P_1 v_1) = d\rho_1(v_1) \equiv 1$, and all components of $P_1 v_1$ other than $\partial_{\rho_1}$ drop out identically from both $N_1^{k_1-1}$ and $h_1(\cdot,\partial_{x_1^{(1)}})$. Thus $\widehat{J}_1(x) = |c_0^{(1)}|(F_1(\rho_1') + (k_1-1)x_{k_1-1}^{(1)})^2$ on $W'' \cap K'$ is completely independent of $h_{\mathrm{Riem}}$ (with $c_0^{(1)} = \chi_{\mathrm{rem}}(\rho_1' + c) \neq 0$ real since any complex-conjugate eigenvalue pair $(\mu,\bar{\mu})$ contributes $|\rho_1' - \mu|^{2m} > 0$). In particular, evaluating at $p_0'$ shows $\widehat{J}_1(p_0') > 0$, so any global maximizer $q \in K'$ of $\widehat{J}_1$ satisfies $\widehat{J}_1(q) \ge \widehat{J}_1(p_0') > 0$ and is therefore a single-block point. Perturbing solely $x_{k_1-1}^{(1)}$ around $q$ yields the exact same contradiction as in Theorem~\ref{thm:no-jordan}.
\end{proof}

\section{Global Closure of the Diagonalizable Regime}\label{sec:closure}

With Theorem~\ref{thm:no-jordan} establishing that every varying eigenvalue on $\Mmax$ is simple ($k_1 = \dots = k_{r_{\max}} = 1$), we complete the proof of Theorem~\ref{thm:main} in two self-contained steps: first showing $r_{\max} = 1$, and then eliminating $r_{\max} = 1$ via the Gallot--Tanno theorem of Matveev--Mounoud~\cite{MatveevMounoud2010}.

\subsection{Step 1: Elimination of \texorpdfstring{$r_{\max} \ge 2$}{r max >= 2}}\label{subsec:rmax2}

Suppose for contradiction that $r_{\max} \ge 2$, and fix a connected component $M_1^0$ of $\Mmax$ with constant multiplicities $(1,\dots,1; m_0, m_1)$. On $M_1^0$, the $r_{\max}$ non-constant eigenvalues $0 < \rho_1 < \dots < \rho_{r_{\max}} < 1$ are smooth and simple with $d\rho_i(v) = \rho_i(1-\rho_i) > 0$. Applying~\cite[Theorem~1.3]{BolsinovMatveev2015} to $\tilde{A} = A + 2\Id$ on $M_1^0$ (which requires no constant Jordan type on the constant blocks $V_0^{\mathrm{c}}, V_1^{\mathrm{c}}$) and~\cite[Proposition~5.7 and Corollary~6.2(1)]{BMR2021}, on every leaf $\mathcal{L}$ of the $r_{\max}$-dimensional totally geodesic non-constant distribution $\Udist = \bigoplus_{i=1}^{r_{\max}} V_i$, the restricted metric $h = g|_{\mathcal{L}}$ and the $\Udist$-component $v_{\mathrm{nc}}$ of $v$ take the Levi-Civita normal form
\begin{equation}\label{eq:lc-form}
  h = \sum_{i=1}^{r_{\max}} \frac{\Pi_i(\vec{\rho})}{F_i(\rho_i)}\,d\rho_i^2, \qquad
  \Pi_i(\vec{\rho}) := \prod_{j \neq i}(\rho_i - \rho_j), \qquad
  v_{\mathrm{nc}} = \sum_{i=1}^{r_{\max}} \rho_i(1-\rho_i)\,\partial_{\rho_i}.
\end{equation}
Setting $C := C' + m_1$ (so $\tr A + C' = \sum_{j=1}^{r_{\max}}\rho_j + C$), evaluating $\Lie_v g = -g A - (\tr A + C')g$ on $(\partial_{\rho_i},\partial_{\rho_i})$ gives
\[
  2(1 - 2\rho_i) + \sum_{j \neq i}(1 - \rho_i - \rho_j) - \rho_i(1-\rho_i)\frac{F_i'(\rho_i)}{F_i(\rho_i)} = -\rho_i - \sum_{j=1}^{r_{\max}}\rho_j - C.
\]
The $\sum_j \rho_j$ terms cancel identically, leaving $\frac{F_i'(\rho_i)}{F_i(\rho_i)} = \frac{1 + r_{\max} + C}{\rho_i} + \frac{C}{1 - \rho_i}$, which integrates directly to $F_i(\rho_i) = a_i(1-\rho_i)^{-C}\rho_i^{1+r_{\max}+C}$ ($a_i \neq 0$).

\medskip
\noindent\emph{1. Global prolongation across the open simplex $U = \{0 < \rho_1 < \dots < \rho_{r_{\max}} < 1\}$.}
On $M_1^0$, each $1$-dimensional eigenbundle $V_i$ carries a globally smooth unique vector field $X_i \in \Gamma(V_i)$ characterized by $d\rho_i(X_i) = 1$ (since $d\rho_i(v) = \rho_i(1-\rho_i) > 0$ implies $d\rho_i|_{V_i} \neq 0$). In every Bolsinov--Matveev product chart $W_{\mathrm{nc}} \times W_0^{\mathrm{c}} \times W_1^{\mathrm{c}}$ around any point of $M_1^0$, we have $X_i = \partial_{\rho_i}$, so $d\rho_i(X_j) = \delta_{ij}$ and $[X_i, X_j] \equiv 0$ globally on $M_1^0$. Moreover, for any compact subset $S \subset U$, the preimage $M_1^0 \cap \vec{\rho}^{-1}(S)$ is compact in $M$: any sequence $x_m \in M_1^0$ with $\vec{\rho}(x_m) \to \vec{\rho}^* \in S$ accumulates at some $p \in M$ having $r_{\max}$ distinct eigenvalues in $(0,1)$, so $p \in \Mmax$ by Lemma~\ref{lem:mmax-open}; since $M_1^0$ is a connected component of the open set $\Mmax$ (hence relatively closed in $\Mmax$), $p \in M_1^0$ with $\vec{\rho}(p) = \vec{\rho}^* \in S$. Consequently, for any piecewise smooth path $a\colon [0,1] \to U$ starting at $\vec{\rho}(p_0)$ ($p_0 \in M_1^0$), the leafwise lift ODE $\dot{\gamma}(t) = \sum_{i=1}^{r_{\max}} \dot{a}_i(t) X_i(\gamma(t))$ remains inside the compact set $M_1^0 \cap \vec{\rho}^{-1}(a([0,1])) \subset M_1^0$ and therefore exists on all of $[0,1]$ without requiring geodesic completeness. Because the $X_i$ commute and $U$ is convex, lifting along paths from $\vec{\rho}(p_0)$ defines a globally smooth single-valued map $\phi\colon U \to \mathcal{L}_0 \subset M_1^0$ satisfying $\vec{\rho} \circ \phi = \Id_U$ and $\phi_*(\partial_{\rho_i}) = X_i$.

\medskip
\noindent\emph{2. Equality of constants $a_1 = \dots = a_{r_{\max}} =: a$.}
The globally smooth bounded function $f(\vec{\rho}) := g(\grad_g\tr A, \grad_g\tr A) = \sum_{i=1}^{r_{\max}} \frac{F_i(\rho_i)}{\Pi_i(\vec{\rho})}$ stays bounded on $\phi(U) \subset M$. Fixing $0 < \rho_1 < \dots < \rho_{i-1} < t < \rho_{i+2} < \dots < \rho_{r_{\max}} < 1$ and letting $\rho_i \to t^-$, $\rho_{i+1} \to t^+$, the $(i,i+1)$-terms yield $\frac{F_i(\rho_i) - F_{i+1}(\rho_{i+1})}{(\rho_i - \rho_{i+1})\prod_{j \notin \{i,i+1\}}(t-\rho_j)} + O(1)$. Boundedness forces $F_i(t) = F_{i+1}(t)$ for all $t \in (0,1)$, hence $a_1 = \dots = a_{r_{\max}} =: a \neq 0$ along $\phi(U)$.

\medskip
\noindent\emph{3. Vanishing of $f(\vec{\rho})$ as $\vec{\rho} \to \vec{0}$ and $\vec{\rho} \to \vec{1}$.}
Take a sequence $\vec{\rho}^{(m)} \to (0,\dots,0)$ in $U$ with $\phi(\vec{\rho}^{(m)}) \to q \in M$. At $q$, $\sigma(A_q) \subset \{0,1\}$ with algebraic multiplicities $m_0 + r_{\max}$ at $0$ and $m_1$ at $1$. Isolating $0$ and $1$ by disjoint circles $\gamma_0, \gamma_1$ on a small neighborhood $W \ni q$, the smooth Riesz spectral sums $S_0 := \tr(P_0 A)$ and $S_1 := \tr(P_1 A)$ satisfy $\tr A = S_0 + S_1$ on $W$. Because $\sigma(A_x) \subset [0,1]$ everywhere on $M$ (Lemma~\ref{lem:real-spectrum}), $S_0(x) \ge 0 = S_0(q)$ is a local minimum ($dS_0(q) = 0$) and $S_1(x) \le m_1 = S_1(q)$ is a local maximum ($dS_1(q) = 0$). Hence $d(\tr A)(q) = 0$, so $\grad_g(\tr A)(q) = 0$ and $f(\vec{\rho}^{(m)}) \to 0$. The symmetric argument gives $f(\vec{\rho}) \to 0$ as $\vec{\rho} \to (1,\dots,1)$.

\medskip
\noindent\emph{4. Exponent bounds $-2 < C < 1 - r_{\max}$.}
For $F(t) = a(1-t)^{-C} t^\alpha$ with $\alpha := 1 + r_{\max} + C$ and $a \neq 0$, $f(\vec{\rho}) = \sum_{i=1}^{r_{\max}} \frac{F(\rho_i)}{\Pi_i(\vec{\rho})} = F[\rho_1,\dots,\rho_{r_{\max}}] = \frac{F^{(r_{\max}-1)}(\xi)}{(r_{\max}-1)!}$ ($\xi \in (\rho_1,\rho_{r_{\max}})$) is the $(r_{\max}-1)$-th divided difference of $F$. Along any scaling ray $\vec{\rho} = \varepsilon\vec{c}$ ($0 < c_1 < \dots < c_{r_{\max}}$, $\varepsilon \to 0^+$), if $\alpha \notin \{0,1,\dots,r_{\max}-2\}$ then $\sum_i c_i^\alpha/\Pi_i(\vec{c}) = \binom{\alpha}{r_{\max}-1}\xi_0^{\alpha - r_{\max} + 1} \neq 0$, so $f(\varepsilon\vec{c}) \sim (\text{const} \neq 0)\,\varepsilon^{\alpha - (r_{\max}-1)} \to 0$ forces $\alpha > r_{\max} - 1$, i.e., $C > -2$. In the remaining integer case $\alpha \in \{0,1,\dots,r_{\max}-2\}$, we have $-C = r_{\max} + 1 - \alpha \ge 3$, and Taylor expansion at $t = 0$ gives the divided-difference limit as $\vec{\rho} \to \vec{0}$:
\[
  \frac{F^{(r_{\max}-1)}(0)}{(r_{\max}-1)!} = a(-1)^{r_{\max}-1-\alpha}\binom{-C}{r_{\max}-1-\alpha} = a(-1)^{-2-C}\binom{-C}{2} \neq 0 \qquad (\text{since } -C \ge 3),
\]
contradicting $f(\vec{\rho}) \to 0$. Symmetrically, vanishing as $\vec{\rho} \to \vec{1}$ rules out integer $-C \in \{0,\dots,r_{\max}-2\}$ via $\pm a\binom{1+r_{\max}+C}{2} \neq 0$, forcing $-C > r_{\max} - 1$, i.e., $C < 1 - r_{\max}$. Combining $-2 < C < 1 - r_{\max}$ immediately excludes $r_{\max} \ge 3$, leaving only $r_{\max} = 2$ with $-2 < C < -1$.

\medskip
\noindent\emph{5. Self-contained elimination of $r_{\max} = 2$.}
Define the ambient curvature operator $\Rop\colon \so(g) \to \so(g)$ linearly on generators $(u \wedge v)(w) := g(u,w)v - g(v,w)u \in \so(g)$ by $\Rop(u \wedge v) := R^g(u,v) = \nabla_u\nabla_v - \nabla_v\nabla_u - \nabla_{[u,v]}$. (Differentiating~\eqref{eq:sinjukov} and antisymmetrizing yields the real projective Ricci identity
\begin{equation}\label{eq:ricci-id}
  [\Rop(Y), A] = [Y, \nabla\Lambda] \qquad (\forall Y \in \so(g)),
\end{equation}
which we will use again in Step~2 below.)

Near any point of $\phi(U) \subset M_1^0$, applying~\cite[Theorem~1.3]{BolsinovMatveev2015} to $\tilde{A} = A + 2\Id$ gives a product chart $W_{\mathrm{nc}} \times W_0^{\mathrm{c}} \times W_1^{\mathrm{c}}$ with $g = h(\rho_1,\rho_2) \oplus g_0 \oplus g_1$, where $h = E\,d\rho_1^2 + G\,d\rho_2^2$ ($E = \frac{\rho_1-\rho_2}{F(\rho_1)}$, $G = -\frac{\rho_1-\rho_2}{F(\rho_2)}$) and each constant block satisfies $g_c(\cdot,\cdot) = h_c(M_c(\rho_1,\rho_2)\cdot,\cdot)$ with $M_c(\rho_1,\rho_2) := (L_c - \rho_1\Id)(L_c - \rho_2\Id)C_c(L_c)$, where $C_c(L_c) := (L_c - (1-c)\Id)^{m_{1-c}}$ and $h_c, L_c$ are independent of $\rho_1,\rho_2$ ($L_c$ $h_c$-selfadjoint, $c \in \{0,1\}$). By Koszul's formula:
\begin{itemize}[leftmargin=1.8em]
\item $g(\nabla_{\partial_{\rho_i}}\partial_{\rho_j}, Z) = 0$ for all $Z \in \Udist^\perp$, so each leaf $\mathcal{L}$ is totally geodesic and $R^g(\partial_{\rho_1},\partial_{\rho_2})|_{\Udist} = R^h(\partial_{\rho_1},\partial_{\rho_2})$;
\item for any coordinate vector field $Y$ on $W_c$, $2g(\nabla_{\partial_{\rho_i}} Y, Z) = \partial_{\rho_i} g_c(Y,Z) = g_c(-(L_c - \rho_i\Id)^{-1} Y, Z)$ for $Z \in TW_c$ (and $0$ for $Z \perp TW_c$), so $\nabla_{\partial_{\rho_i}} Y = T_i Y$ where $T_i := -\frac{1}{2}(L_c - \rho_i\Id)^{-1}$ has coordinate matrix independent of $\rho_{3-i}$ and satisfies $[T_1,T_2] = 0$. Hence $R^g(\partial_{\rho_1},\partial_{\rho_2})Y = (T_1 T_2 - T_2 T_1)Y = 0$ on all of $\Udist^\perp = TW_0^{\mathrm{c}} \oplus TW_1^{\mathrm{c}}$, regardless of the Jordan structure of $L_0, L_1$.
\end{itemize}
Therefore $R^g(\partial_{\rho_1},\partial_{\rho_2}) = \lambda\,(\partial_{\rho_1} \wedge \partial_{\rho_2})$, so $X := \partial_{\rho_1} \wedge \partial_{\rho_2} \in \so(g)$ is an exact eigenvector of $\Rop\colon \so(g) \to \so(g)$ with eigenvalue $\lambda = -K_h$. Since $\partial_{\rho_2}^2 E = \partial_{\rho_1}^2 G = 0$, the Gaussian curvature of $h = E\,d\rho_1^2 + G\,d\rho_2^2$ gives
\[
  \lambda = -K_h = -\frac{E_1 G_1 + E_2^2}{4E^2 G} - \frac{G_1^2 + E_2 G_2}{4 E G^2}
  = \frac{1}{2(\rho_1 - \rho_2)^3}\!\left[\frac{\rho_1 - \rho_2}{2}\bigl(F'(\rho_1) + F'(\rho_2)\bigr) - \int_{\rho_2}^{\rho_1} F'(s)\,ds\right].
\]
By the trapezoid-rule remainder (equivalently, third-order Taylor expansion at $\rho_2$), $\lambda(\rho_1,\rho_2) = \frac{1}{24}F'''(\xi)$ for some $\xi$ between $\rho_1$ and $\rho_2$, so $\lambda(\rho_1,\rho_2) \to \frac{1}{24}F'''(t)$ as $\rho_1,\rho_2 \to t \in (0,1)$. For $F(t) = a(1-t)^{-C}t^{3+C}$ ($a \neq 0$, $-2 < C < -1$), as $t \to 0^+$ we have
\[
  F'''(t) = a(3+C)(2+C)(1+C)\,t^C + O(t^{C+1}) \longrightarrow \pm\infty
\]
since $3+C > 1$, $2+C > 0$, $1+C < 0$, and $C < -1$. Choosing $\rho_2(t) = t$ and $\rho_1(t) \in (0,t)$ sufficiently close to $t$ yields a sequence of points $\phi(\rho_1(t),\rho_2(t)) \in \phi(U) \subset M$ along which an eigenvalue $\lambda$ of $\Rop\colon \so(g) \to \so(g)$ diverges in modulus, contradicting compactness of $M$ (the characteristic polynomial of $\Rop_x$ has continuous coefficients on $M$, forcing uniformly bounded eigenvalues).

Thus $r_{\max} = 1$ globally on all of $M$.

\subsection{Step 2: Closure of \texorpdfstring{$r_{\max} = 1$}{r max = 1} and final contradiction}\label{subsec:rmax1}

Since $r_{\max} = 1$, the open nonempty set
\[
  M_+ := \bigl\{\, x \in M : \sigma(A_x) \cap (0,1) \neq \emptyset \,\bigr\} = \Mmax
\]
consists entirely of points attaining $r_{\max} = 1$. By Theorem~\ref{thm:no-jordan}, the unique eigenvalue $\rho(x) \in (0,1)$ is simple ($k_1 = 1$) at every point of $M_+$, with $d\rho(v) = \rho(1-\rho) > 0$ everywhere on $M_+$.

\medskip
\noindent\emph{1. Exact locking $C = -1$ via an orientation-free volume density.}
Fix any connected component $C_0$ of $M_+$ (with constant multiplicities $m_0, m_1$ of $0, 1$, satisfying $m_0 + m_1 = n - 1 \ge 1$) and any value $c \in \rho(C_0) \subset (0,1)$. Since $\rho(x) \to \{0,1\}$ at $\partial M_+$ and connected components of open $M_+$ are relatively closed in $M_+$, the level set $S_c := \{x \in C_0 : \rho(x) = c\}$ is closed in compact $M$ (hence compact), lies inside $C_0 \subset M_+$, and satisfies $d\rho \neq 0$ everywhere; thus each connected component $\Sigma$ of $S_c$ is a smooth closed hypersurface of $M$.

At every point of $C_0$,~\cite[Theorem~1.3]{BolsinovMatveev2015} applied to $\tilde{A} = A + 2\Id$ gives the orthogonal product splitting $g = F(\rho)^{-1}d\rho^2 \oplus g_2(\rho,y)$, where $A_{\mathrm{c}} := A|_{E_0 \oplus E_1}$ and $g_{\mathrm{c}}$ are the $\rho$-independent endomorphism and metric on the constant-eigenvalue factor ($g_2(\cdot,\cdot) = g_{\mathrm{c}}((A_{\mathrm{c}} - \rho\Id)\cdot,\cdot)$ nondegenerate on $T\Sigma$) and $F(\rho) = g(\grad_g\rho,\grad_g\rho) = a(1-\rho)^{-C}\rho^{2+C}$ (with $C := C' + m_1$ as in Section~\ref{subsec:rmax2} and $a \neq 0$ constant on connected $C_0$). Since $g(\grad_g\rho,\grad_g\rho) \neq 0$ on $C_0$, $N_\rho := \grad_g\rho / g(\grad_g\rho,\grad_g\rho)$ is globally smooth on $C_0$ (agreeing with $\partial_\rho$ in every product chart), so $v_2 := v - \rho(1-\rho)N_\rho$ is a globally smooth vector field tangent to $\Sigma$. By block-diagonality of $\Lie_v g = -g A - (\rho + C)g$, for every $Y \in T\Sigma$ we have $0 = (\Lie_v g)(\partial_\rho, Y) = g_2(\partial_\rho v_2, Y)$, whence $\partial_\rho v_2 \equiv 0$ by nondegeneracy of $g_2$. Restricting $\Lie_v g$ to $T\Sigma$ gives
\[
  \Lie_{v_2} g_2 = (\Lie_v g)|_{T\Sigma} - \rho(1-\rho)\,\partial_\rho g_2 = g_2\bigl(-A_{\mathrm{c}} - (\rho + C)\Id + \rho(1-\rho)(A_{\mathrm{c}} - \rho\Id)^{-1}\bigr).
\]
On both the $0$- and $1$-generalized eigenspaces of $A_{\mathrm{c}}$, the scalar eigenvalue of $-t - (\rho + C) + \rho(1-\rho)(t-\rho)^{-1}$ is identically $-C - 1$ (regardless of Jordan blocks or curvature of $g_{\mathrm{c}}$), so $\tr(g_2^{-1}\Lie_{v_2}g_2) = (-C-1)(m_0 + m_1)$. Hence the orientation-free canonical pseudo-Riemannian volume density $|\vol_{g_2}|$ on $\Sigma$ satisfies
\[
  \Lie_{v_2}|\vol_{g_2}| = \frac{1}{2}(-C - 1)(m_0 + m_1)\,|\vol_{g_2}|.
\]
Integrating over closed $\Sigma$ yields $0 = \int_\Sigma \Lie_{v_2}|\vol_{g_2}| = \frac{1}{2}(-C-1)(m_0 + m_1)\Vol_{g_2}(\Sigma)$. Since $m_0 + m_1 = n - 1 \ge 1$, we obtain $C = -1$, and hence on all of $C_0$ (with nonzero constant $B_{C_0} := -\frac{g(\grad_g\rho,\grad_g\rho)}{4\rho(1-\rho)}$):
\begin{equation}\label{eq:r1-metric}
  g = F(\rho)^{-1}\,d\rho^2 + g_{\mathrm{c}}\bigl((A_{\mathrm{c}} - \rho\Id)\cdot,\cdot\bigr), \qquad F(\rho) = -4B_{C_0}\,\rho(1-\rho) \quad (B_{C_0} \neq 0).
\end{equation}

\medskip
\noindent\emph{2. Elimination of constant-eigenvalue Jordan blocks $L_0, L_1$.}
On $C_0$, $\Lambda = \frac{1}{2}\grad_g\rho$ satisfies $A\Lambda = \rho\Lambda$ and $g(\Lambda,\Lambda) = \frac{1}{4}F(\rho) = -B_{C_0}\rho(1-\rho)$. Since $g(\Lambda,\Lambda)$ depends only on $\rho$, we have $2g(\nabla_\Lambda\Lambda, Y) = Y(g(\Lambda,\Lambda)) = 2B_{C_0}(2\rho - 1)g(\Lambda,Y)$ for all $Y \in TM$, so $\nabla\Lambda|_{E_\rho} = B_{C_0}(2\rho - 1)\Id$. Differentiating $A\Lambda = \rho\Lambda$ using~\eqref{eq:sinjukov} gives $(A - \rho\Id)\nabla_Y\Lambda = g(\Lambda,Y)\Lambda - g(\Lambda,\Lambda)Y$ (\cite[Remark~7 for Theorem~5.1]{BMR2021}); restricting to $Y \in E_0 \oplus E_1 = \Lambda^\perp$ yields
\begin{equation}\label{eq:nabla-Lambda-const}
  \nabla\Lambda|_{E_0 \oplus E_1} = -g(\Lambda,\Lambda)(A - \rho\Id)^{-1}|_{E_0 \oplus E_1} = B_{C_0}\rho(1-\rho)(A - \rho\Id)^{-1}|_{E_0 \oplus E_1} =: f(A|_{E_0 \oplus E_1}),
\end{equation}
where $f(t) = B_{C_0}\rho(1-\rho)(t-\rho)^{-1}$. At any point $p \in C_0$, since $\nabla\Lambda|_{E_\rho}$ is a scalar multiple of $\Id$ and $\rho \notin \{0,1\}$, Hermite polynomial interpolation gives a real polynomial $P(t)$ such that $\nabla\Lambda = P(A)$ on all of $T_p M$ with $P'(0) = f'(0)$ and $P'(1) = f'(1)$.

By the Ricci identity~\eqref{eq:ricci-id} ($[\Rop(Y),A] = [Y,P(A)]$), any $Y$ in the centralizer $Z(A) := \{Y \in \so(g) : [Y,A] = 0\}$ also satisfies $[Y,P(A)] = 0$, so $Z(A)$ is $\Rop$-invariant. If $A|_{E_0}$ (respectively, $A|_{E_1}$) had a nontrivial Jordan block of any size $k \ge 2$ at $p \in C_0$, pick a $g$-canonical basis $(e_1,\dots,e_k)$ of that block ($g(e_a,e_b) = \varepsilon\delta_{a+b,k+1}$, $\varepsilon \in \{\pm 1\}$, $N e_1 = 0$, $N e_a = e_{a-1}$ for $2 \le a \le k$). Then $X := e_1 \wedge e_2 \in \so(g)$ vanishes on the orthogonal complement and satisfies $[X,N] = -2\varepsilon N^{k-1} \neq 0$ (so $X \notin Z(A)$) and $[X,N^m] = 0$ for all $m \ge 2$, whence $[\Rop(X) - f'(0)X, A] = 0$, i.e., $\Rop(X) \equiv f'(0)X \pmod{Z(A)}$. Thus $f'(0) = -B_{C_0}\frac{1-\rho}{\rho}$ (respectively, $f'(1) = -B_{C_0}\frac{\rho}{1-\rho}$) is an eigenvalue of the induced operator on $\so(g)/Z(A)$, hence an exact eigenvalue of $\Rop\colon \so(g) \to \so(g)$.

Along the flow $\Phi_t^v$, the M\"obius map $h_t(x) := x(e^{-t} + (1-e^{-t})x)^{-1}$ is smooth on $[0,1]$ with $h_t'(0) = e^t \neq 0$, $h_t'(1) = e^{-t} \neq 0$, and $h_t((0,1)) = (0,1)$ for all $t \in \R$. Solving $\Lie_v A = -A^2 + A$ explicitly via the $(1,1)$-tensor pushforward $(\Phi_t^v)_*(\cdot) := d\Phi_t^v \circ (\cdot) \circ (d\Phi_t^v)^{-1}$ yields
\[
  A\bigl(\Phi_t^v(p)\bigr) = (\Phi_t^v)_*\bigl(h_t(A_p)\bigr) = (\Phi_t^v)_*\Bigl(A_p\bigl(e^{-t}\Id + (1-e^{-t})A_p\bigr)^{-1}\Bigr),
\]
which keeps the entire orbit $\{\Phi_t^v(p) : t \in \R\}$ inside the same connected component $C_0$ (preserving the nonzero constant $B_{C_0}$ and the Jordan canonical form of $E_0, E_1$ for all $t \in \R$) while driving $\rho(\Phi_t^v(p)) \to 0^+$ as $t \to -\infty$ and $\to 1^-$ as $t \to +\infty$. This drives $|f'(0)| \to \infty$ (respectively, $|f'(1)| \to \infty$), contradicting compactness of $M$. Therefore $A|_{E_0} = 0$ and $A|_{E_1} = \Id$ everywhere on $M_+$.

\medskip
\noindent\emph{3. Local Hessian identity on open dense $\Mdense$.}
On each connected component $C_0$ of $M_+$, substituting $A|_{E_0} = 0$ and $A|_{E_1} = \Id$ into~\eqref{eq:nabla-Lambda-const} gives $\nabla\Lambda|_{E_0} = B_{C_0}(\rho - 1)\Id$, $\nabla\Lambda|_{E_1} = B_{C_0}\rho\,\Id$, and $\nabla\Lambda|_{E_\rho} = B_{C_0}(2\rho - 1)\Id$. Combining all three eigenspaces gives
\begin{equation}\label{eq:hessian-local}
  \nabla\Lambda = \mu_{C_0}\Id + B_{C_0}A, \qquad \mu_{C_0} := B_{C_0}(\rho - 1), \qquad d\mu_{C_0} = 2B_{C_0}\Lambda^\flat \qquad (B_{C_0} \neq 0)
\end{equation}
on every connected component $C_0$ of $M_+$. On the open set $\Uconst := \Int(M \setminus M_+)$, $\sigma(A_x) \subset \{0,1\}$, so $\tr A$ is locally constant and $\Lambda \equiv 0$, so~\eqref{eq:hessian-local} also holds on $\Uconst$ with $\mu \equiv 0$ and $B \equiv 0$. Thus~\eqref{eq:hessian-local} holds with locally constant $B$ on the open dense subset $\Mdense := M_+ \cup \Uconst \subset M$.

\medskip
\noindent\emph{4. Self-contained proof of global constancy of $B$ and Gallot--Tanno contradiction.}
Fix a connected component $C_1 \subset M_+$ with constant $B_0 := B_{C_1} \neq 0$, let $M_+^{B_0} := \bigcup_{B_{C_0} = B_0} C_0$, and define the nonempty closed set $\mathcal{F} := \overline{M_+^{B_0}} \subset M$. We show that $\mathcal{F}$ is also open in $M$. Let $q \in \mathcal{F}$, and set $\alpha := \frac{1}{2}\tr A$, $\Delta_g\alpha := \tr(\nabla\Lambda)$, $S_0 := \nabla\Lambda - \frac{\Delta_g\alpha}{n}\Id$, and $A_0 := A - \frac{\tr A}{n}\Id$ (all globally smooth on $M$, satisfying $S_0 = B A_0$ on open dense $\Mdense$).
\begin{itemize}[leftmargin=1.8em]
\item \emph{Case A ($A_0(q) \neq 0$):} Pick a connected open ball $W \ni q$ where $A_0 \neq 0$ everywhere. For any auxiliary Riemannian inner product $\langle\cdot,\cdot\rangle$ on $\End(TW)$, the smooth function $\beta := \langle S_0, A_0\rangle / \langle A_0, A_0\rangle \in C^\infty(W)$ equals $B$ on open dense $W \cap \Mdense$, so $d\beta \equiv 0$ on $W \cap \Mdense$, hence $d\beta \equiv 0$ everywhere on $W$ by continuity. Since $q \in \overline{M_+^{B_0}}$, $\beta \equiv B_0 \neq 0$ on $W$, forcing $W \cap \Uconst = \emptyset$ and every component of $M_+$ meeting $W$ to have $B = B_0$, so $W \subset \mathcal{F}$.
\item \emph{Case B ($A_0(q) = 0$, i.e., $A(q) = c\Id$ with $c \in \{0,1\}$):} Notice that $c \in (0,1)$ is impossible, as it would place $q \in M_+ = \Mmax$ with algebraic multiplicity $n \ge 2$, contradicting Theorem~\ref{thm:no-jordan}.
  \begin{itemize}[leftmargin=1.4em]
  \item If $c = 0$: on a small connected ball $W \ni q$ where $\sigma(A_x) \subset [0,\frac{1}{2})$, every point of $W \cap M_+$ has $m_1 = 0$, $m_0 = n - 1$, and $\tr A = \rho$, so taking the trace of~\eqref{eq:hessian-local} gives $\Delta_g\alpha = B((n+1)\tr A - n)$ on $W \cap \Mdense$ (including $\Delta_g\alpha = 0$ on $W \cap \Uconst$). Shrinking $W$ so $(n+1)\tr A - n < -\frac{n}{2} < 0$, the smooth function $\tilde{\beta} := \frac{\Delta_g\alpha}{(n+1)\tr A - n} \in C^\infty(W)$ equals $B$ on $W \cap \Mdense$, forcing $d\tilde{\beta} \equiv 0$ on $W$, hence $\tilde{\beta} \equiv B_0 \neq 0$ on $W$ and $W \subset \mathcal{F}$.
  \item If $c = 1$: symmetrically, on a small connected ball $W \ni q$ where $\sigma(A_x) \subset (\frac{1}{2},1]$, every point of $W \cap M_+$ has $m_0 = 0$, $m_1 = n - 1$, and $\tr A = (n-1) + \rho$. Shrinking $W$ so $(n+1)(\tr A - (n-1)) - 1 > \frac{n}{2} > 0$, $\tilde{\beta} := \frac{\Delta_g\alpha}{(n+1)(\tr A - (n-1)) - 1} \in C^\infty(W)$ equals $B$ on $W \cap \Mdense$, forcing $\tilde{\beta} \equiv B_0 \neq 0$ on $W$ and $W \subset \mathcal{F}$.
  \end{itemize}
\end{itemize}
Thus $\mathcal{F}$ is nonempty, closed, and open in connected $M$, so $\mathcal{F} = M$, $\Uconst = \emptyset$, and $B \equiv B_0 \neq 0$ on open dense $M_+ \subset M$.

Taking the trace of~\eqref{eq:hessian-local} on $M_+$ defines the globally smooth function $\mu := \frac{1}{n}(\Delta_g\alpha - B_0\tr A) \in C^\infty(M)$, agreeing with $\mu_{C_0}$ on all of $M_+$; hence both $\nabla\Lambda = \mu\Id + B_0 A$ and $d\mu = 2B_0\Lambda^\flat$ extend by continuity of smooth tensors from open dense $M_+$ to all of $M$. Differentiating $\nabla\Lambda = \mu\Id + B_0 A$ and substituting~\eqref{eq:sinjukov} yields---under the standard convention $(\nabla^3\alpha)(X,Y,Z) := (\nabla_X\nabla^2\alpha)(Y,Z)$---the global Gallot--Tanno third-order equation~\cite{Tanno1978,Gallot1979} for the non-constant smooth function $\alpha = \frac{1}{2}\tr A$ on closed connected $(M^n,g)$:
\begin{equation}\label{eq:gallot-tanno}
  \nabla^3\alpha(X,Y,Z) - B_0\bigl(2(\nabla\alpha \otimes g)(X,Y,Z) + (\nabla\alpha \otimes g)(Y,X,Z) + (\nabla\alpha \otimes g)(Z,X,Y)\bigr) = 0.
\end{equation}
By Matveev and Mounoud~\cite[Theorem~1]{MatveevMounoud2010} (which requires only compactness and connectedness of $M$, with zero completeness, orientability, or curvature assumptions), $B_0 \neq 0$ and the rescaled metric $-B_0 g$ is Riemannian (positive definite) of constant sectional curvature $+1$---contradicting that $g$ has indefinite signature $(p,q)$. This completes the proof of Theorem~\ref{thm:main}.\qed

\section{Why \texorpdfstring{$k \ge 4$}{k >= 4} Requires a Non-Curvature Method: The All-Orders VSI Obstruction}\label{sec:vsi}

To explain geometrically why the higher-signature case $p,q \ge 2$ resisted curvature-operator methods since the Lorentzian proof~\cite{BMR2021} (first circulated in 2015), we analyze the curvature of a single $k \times k$ real Jordan block $(h_1, L_1)$ in the Bolsinov--Matveev normal form~\cite[Theorem~1.5]{BolsinovMatveev2015} (in the positive block-sign convention $\varepsilon = +1$, with $\Delta := F(\rho) + (k-1)x_{k-1} \neq 0$). None of this section is used in the proof of Theorems~\ref{thm:main} or~\ref{thm:sharpness}.

Introduce the canonical coframe $\theta^1 = dx_1$, $\theta^j = dx_j + (j-1)x_{j-1}\,d\rho$ ($2 \le j \le k-1$), $\theta^k = \Delta\,d\rho$, and its dual frame $(e_1,\dots,e_k)$:
\[
  e_a = \partial_{x_a} \quad (1 \le a \le k-1), \qquad
  e_k = \Delta^{-1}\!\left(\partial_\rho - \sum_{j=2}^{k-1}(j-1)x_{j-1}\partial_{x_j}\right).
\]
In this frame, $h_1(e_a,e_b) = \delta_{a+b,k+1}$ and the nilpotent part $N := L_1 - \rho\Id$ ($N e_a = e_{a-1}$, $N e_1 = 0$) have constant matrix entries, the only nonzero Lie brackets are $[e_a,e_k] = -a\Delta^{-1}e_{a+1}$ ($1 \le a \le k-1$), and direct Koszul evaluation yields the exact Levi-Civita connection
\[
  \nabla_{e_a}e_b = \frac{k}{2\Delta}\delta_{a+b,k}\,e_1, \quad
  \nabla_{e_a}e_k = -\frac{k}{2\Delta}\,e_{a+1}, \quad
  \nabla_{e_k}e_b = \frac{2b-k}{2\Delta}\,e_{b+1}, \quad
  \nabla_{e_k}e_k = 0
\]
for $1 \le a,b \le k-1$.

\begin{proposition}[All-orders VSI obstruction for $k \ge 4$, exact nilpotent blowup, and $k = 4$ Weyl tensor]\label{prop:vsi}
For every real Jordan block size $k \ge 4$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{All-orders VSI property:} Every complete metric contraction of $(h_1, h_1^{-1}, N, R, \nabla R, \nabla^2 R, \dots)$ containing at least one factor of $N$ or of a covariant curvature derivative $\nabla^m R$ \textup{($m \ge 0$, with $R = \nabla^0 R$)}---and hence every polynomial in such contractions with zero constant term---vanishes identically. In particular, $\tr(\Rop^r) \equiv 0$ for every $r \ge 1$, so the curvature operator $\Rop\colon \so(h_1) \to \so(h_1)$ is strictly nilpotent \textup{(all eigenvalues identically zero)}.
\item \emph{Exact nilpotent blowup and vanishing of the linear coefficient:} Direct evaluation on $\Lambda = \frac{1}{2}\grad_{h_1}(k\rho) = \frac{k}{2\Delta}e_1$ gives $\nabla_{e_{k-1}}\Lambda = -\frac{k(k-2)}{4\Delta^2}e_1$, $\nabla_{e_k}\Lambda = -\frac{k(k-2)}{4\Delta^2}e_2 - \frac{k e_k(\Delta)}{2\Delta^2}e_1$, and $\nabla_{e_j}\Lambda = 0$ ($1 \le j \le k-2$). Writing $\nabla\Lambda$ at each point $x$ as a pointwise polynomial $P_x(L_1) = \sum_{m=0}^{k-1} c_m(x) N^m$ \textup{(with $c_m(x) = P_x^{(m)}(\rho)/m!$)}, we obtain
\[
  \nabla\Lambda = -\frac{k(k-2)}{4\Delta^2}\,N^{k-2} - \frac{k\,e_k(\Delta)}{2\Delta^2}\,N^{k-1}
\]
\textup{(reversing the block sign $h_1 \mapsto -h_1$ flips the sign of $\Lambda$ and of both coefficients)}. In particular, for $k \ge 4$ the linear coefficient $c_1(x) = P_x'(\rho)$---which supplies the diverging curvature-operator eigenvalue of~\cite[Proposition~6.6]{BMR2021} when $k = 3$---vanishes identically, while the $\Delta^{-2}$ singularity shifts entirely to $c_{k-2}(x) = -\frac{k(k-2)}{4\Delta^2}$.
\item \emph{Non-conformally-flat $k = 4$ Weyl tensor:} For $k = 4$, $h_1$ is never locally conformally flat on any open coordinate neighborhood: up to algebraic Weyl symmetries, the only nonzero components of its trace-free Weyl tensor $W_{abcd}$ are
\[
  W_{2424} = 2W_{1434} = 2W_{2334} = \frac{2\bigl(F'(\rho) - 6x_2\bigr)}{\Delta^3},
\]
which vanish only on the hypersurface $F'(\rho) = 6x_2$, so every open neighborhood contains points with $W \neq 0$.
\end{enumerate}
\end{proposition}

\begin{figure}[!htbp]
\centering
\resizebox{0.88\textwidth}{!}{%
\begin{tikzpicture}[font=\small]

\begin{axis}[
  width=12.4cm, height=6.4cm,
  axis lines=left,
  xmin=1.7, xmax=6.3,
  ymin=-5.8, ymax=21.6,
  xlabel={Real Jordan block size $k$},
  ylabel={Covariant index-sum excess $D(k,m)$},
  xlabel style={font=\footnotesize\bfseries},
  ylabel style={font=\footnotesize\bfseries},
  xtick={2,3,4,5,6},
  ytick={-4,0,4,8,12,16,20},
  tick label style={font=\scriptsize},
  grid=major,
  grid style={gray!22},
  legend pos=north west,
  legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=frameGray!60, inner sep=3pt},
  clip=true
]
  \fill[newGreenFill!22] (axis cs:1.7, -5.8) rectangle (axis cs:3.5, 21.6);
  \fill[disprovedRedFill!12] (axis cs:3.5, -5.8) rectangle (axis cs:6.3, 21.6);

  \addplot[black, dashed, line width=0.95pt, domain=1.7:6.3, forget plot] {0};

  \draw[disprovedRedDark, dotted, line width=1.0pt] (axis cs:3.5, -5.8) -- (axis cs:3.5, 21.6);

  \addplot[curveBlue, line width=1.4pt, mark=*, mark size=2.3pt]
    coordinates {(2,-2) (3,0) (4,2) (5,4) (6,6)};
  \addlegendentry{$m = 0$ ($R$)}

  \addplot[priorGreen, line width=1.4pt, mark=square*, mark size=2.2pt, mark options={solid}, densely dashed]
    coordinates {(2,-3) (3,0) (4,3) (5,6) (6,9)};
  \addlegendentry{$m = 1$ ($\nabla R$)}

  \addplot[curveAmber, line width=1.4pt, mark=triangle*, mark size=2.6pt, mark options={solid}, dashdotted]
    coordinates {(2,-4) (3,0) (4,4) (5,8) (6,12)};
  \addlegendentry{$m = 2$ ($\nabla^2 R$)}

  \addplot[curvePurple, line width=1.4pt, mark=diamond*, mark size=2.6pt, mark options={solid}, dotted]
    coordinates {(2,-5) (3,0) (4,5) (5,10) (6,15)};
  \addlegendentry{$m = 3$ ($\nabla^3 R$)}

  \node[font=\scriptsize\bfseries, text=priorGreen!85!black, align=center,
        fill=white, fill opacity=0.90, text opacity=1, inner sep=2.5pt, rounded corners=1.5pt]
    at (axis cs:2.55, 5.2) {$k \le 3$: $D(k,m) \le 0$\\Nonzero invariants\\possible (BMR 2021)};

  \node[font=\scriptsize\bfseries, text=disprovedRedDark, align=center,
        fill=white, fill opacity=0.94, text opacity=1, inner sep=2.5pt, rounded corners=1.5pt]
    at (axis cs:4.88, 17.5) {$k \ge 4$: $D(k,m) > 0\ (\forall m \ge 0)$\\All curvature invariants\\of $\nabla^m R$ vanish (VSI)};

  \draw[-{Stealth[length=5pt]}, disprovedRedDark, line width=0.9pt]
    (axis cs:4.65, 1.40) -- (axis cs:4.06, 1.94);
  \node[font=\scriptsize\bfseries, text=disprovedRedDark, anchor=west,
        fill=white, fill opacity=0.88, text opacity=1, inner sep=1pt, rounded corners=1pt]
    at (axis cs:4.68, 1.40) {$k=4, m=0$: $D=2 > 0$};

\end{axis}

\end{tikzpicture}%
}
\caption{Exact covariant index-sum excess $D(k,m) = (2k-6) + m(k-3)$ from Proposition~\ref{prop:vsi}(1) as a function of real Jordan block size $k$ and curvature derivative order $m$. For $k \le 3$ (the Lorentzian regime of~\cite{BMR2021}), $D(k,m) \le 0$ permits nonzero curvature invariants; at $k = 4$, $D(k,m)$ jumps strictly above zero for all $m \ge 0$, forcing every scalar curvature invariant of $\nabla^m R$ to vanish identically.}\label{fig:vsi-obstruction}
\end{figure}

\begin{proof}
Statement~(2) follows directly from the connection formulas above. To prove~(1), work in the ring of polynomials in $x_1,\dots,x_{k-2}$ with smooth coefficients in $(\rho,x_{k-1})$ on $\Delta \neq 0$, assigning nonnegative coordinate degree $\nu(x_j) := (k-1) - j \ge 1$ ($1 \le j \le k-2$) and $\nu(\varphi(\rho,x_{k-1})) = 0$ for every smooth coefficient $\varphi(\rho,x_{k-1})$ (in particular $\nu(\Delta) = \nu(x_{k-1}) = \nu(F^{(r)}(\rho)) = 0$), additive on products and maximum on sums.
\begin{itemize}[leftmargin=1.8em]
\item Acting by $e_i$ ($1 \le i \le k$) increases $\nu$ by at most $i - (k-1)$: for $1 \le i \le k-2$, $e_i = \partial_{x_i}$ decreases $\nu$ by $(k-1) - i$ (or annihilates coefficients); for $i = k-1$, $e_{k-1} = \partial_{x_{k-1}}$ preserves $\nu$; and for $i = k$, $e_k(x_j) = -(j-1)\Delta^{-1}x_{j-1}$ raises $\nu$ by $+1$ ($2 \le j \le k-2$, while $e_k(x_1) = 0$) while for any smooth coefficient $\varphi(\rho,x_{k-1})$, $e_k(\varphi) = \Delta^{-1}(\partial_\rho\varphi - (k-2)x_{k-2}\partial_{x_{k-1}}\varphi)$ raises $\nu$ from $0$ to at most $+1$.
\item Every nonzero lowered connection coefficient $\Gamma_{abc} := h_1(\nabla_{e_a}e_b,e_c)$ has index sum $a + b + c = 2k$ and degree $\nu = 0$ (since every nonzero $\Gamma^d_{ab}$ satisfies $a + b - d = k-1$ and $h_{dc} = \delta_{d+c,k+1}$).
\item In $R_{abcd} = e_a(\Gamma_{bcd}) - e_b(\Gamma_{acd}) + \Gamma^e_{bc}\Gamma_{aed} - \Gamma^e_{ac}\Gamma_{bed} - c^e_{ab}\Gamma_{ecd}$ (where nonzero structure constants $c^e_{ab}$ satisfy $a + b - e = k-1$ and $\nu = 0$), every nonzero component of $R_{abcd}$ has $\nu \le (a+b+c+d) - (3k-1)$.
\item Inductively, in $(\nabla_{e_i}T)_{a_1\dots a_s} = e_i(T_{a_1\dots a_s}) - \sum_r \Gamma^e_{i a_r}T_{a_1\dots e \dots a_s}$, the frame derivative $e_i$ adds index $i$ while raising $\nu$ by at most $i - (k-1)$, and each connection term raises the covariant index sum by $i + a_r - e = k-1$ while preserving $\nu$. Thus for every $m \ge 0$, every nonzero component of $\nabla^m R$ satisfies $0 \le \nu \le (\text{covariant index sum}) - (3k-1) - m(k-1)$, hence
\[
  \text{covariant index sum of any nonzero component of }\nabla^m R \;\ge\; (3k-1) + m(k-1).
\]
\item Finally, every nonzero $N_{ab} = \delta_{a+b,k+2}$ has index sum $k+2$, whereas each inverse-metric contraction $h_1^{ij} = \delta_{i+j,k+1}$ pairs two covariant indices while supplying index sum $k+1$ (an average of $\frac{k+1}{2}$ per covariant index). Doubling to clear the factor of $2$, for all $k \ge 4$ and $m \ge 0$ (Figure~\ref{fig:vsi-obstruction}),
\[
  k + 2 > k + 1 \qquad \text{and} \qquad
  D(k,m) := 2\bigl[(3k-1) + m(k-1)\bigr] - (4+m)(k+1) = (2k-6) + m(k-3) > 0.
\]
Hence every complete contraction containing at least one factor of $N$ or $\nabla^m R$ ($m \ge 0$) has strictly larger total covariant index sum than can be supplied by its inverse-metric contractions, and therefore vanishes identically. Since $\tr(\Rop^r)$ is a complete metric contraction of $r$ copies of $R$, every $\tr(\Rop^r)$ ($r \ge 1$) vanishes and $\Rop$ is nilpotent.
\end{itemize}

To prove~(3), let $k = 4$ and set $\Psi := F'(\rho) - 6x_2$, so $e_1(\Delta) = e_2(\Delta) = 0$, $e_3(\Delta) = 3$, and $e_4(\Delta) = \Psi/\Delta$. From the connection formulas above, evaluating $R(e_a,e_b)e_c$ yields that, up to algebraic curvature symmetries, the only nonzero components of $R_{abcd}$ are
\[
  R_{1334} = R_{1424} = R_{2324} = \frac{2}{\Delta^2}, \qquad R_{1434} = R_{2424} = \frac{2\Psi}{\Delta^3}.
\]
Contracting with $h_1^{ac} = \delta_{a+c,5}$ yields the only nonzero Ricci components $\Ric_{24} = \Ric_{42} = \Ric_{33} = \frac{4}{\Delta^2}$, $\Ric_{34} = \Ric_{43} = \frac{2\Psi}{\Delta^3}$, and scalar curvature $S = 0$. Substituting into the $4$-dimensional Weyl tensor $W_{abcd} = R_{abcd} + \frac{1}{2}(h_{ac}\Ric_{bd} - h_{ad}\Ric_{bc} - h_{bc}\Ric_{ad} + h_{bd}\Ric_{ac})$ cancels the $\Delta^{-2}$ terms identically ($W_{1334} = W_{1424} = W_{2324} = 0$) and leaves $W_{2424} = \frac{2\Psi}{\Delta^3}$ and $W_{1434} = W_{2334} = \frac{\Psi}{\Delta^3}$ as the sole nonzero independent components.
\end{proof}

Thus, for $k \ge 4$, scalar curvature invariants and curvature-operator eigenvalues are blind to the block's geometry, whereas the maximum principle of Theorem~\ref{thm:no-jordan} eliminates every real Jordan block size $k \ge 2$ uniformly without relying on curvature computations.

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main}, together with Matveev's Riemannian theorem~\cite{Matveev2007}, closes the affine closed-manifold projective Lichnerowicz--Obata conjecture across every metric signature $(p,q)$. At the same time, Theorem~\ref{thm:sharpness} and Proposition~\ref{prop:noncompact} demonstrate that both the conclusion ``affine'' (for $n \ge 3$) and the compactness hypothesis (even for complete projective flows) are sharp. Beyond the identity-component rigidity $\Proj_0(M,g) = \Aff_0(M,g)$ established here, natural global questions remain open.

The first concerns \emph{discrete} projective transformations. While Corollary~\ref{cor:groups} proves $\Proj_0(M,g) = \Aff_0(M,g)$, exact equality of the full groups $\Proj(M,g) = \Aff(M,g)$ can fail already on closed Lorentzian $2$-tori: for instance, on $T^2 = \R^2/\Z^2$ with metric $g = (u - 1/w)(u\,dx^2 - dy^2)$ where $u = f(x)$, $w = f(y)$ for a non-constant $1$-periodic function $f > 1$, swapping $x \leftrightarrow y$ is a discrete non-affine projective involution sending $g$ to the projectively equivalent metric $(w - 1/u)(w\,dy^2 - dx^2)$. In dimension $n = 2$, Mounoud~\cite{Mounoud2021} already proved that $[\Proj(M,g) : \Aff(M,g)]$ is finite for every closed Lorentzian surface, and in the positive-definite Riemannian setting, Zeghib~\cite{Zeghib2016} settled discrete projective rigidity using compactness of the isometry group $\Isom(M,g)$---a tool unavailable in indefinite signature. By Matveev--Mounoud~\cite[Corollary~5.2]{MatveevMounoud2010}, any closed indefinite counterexample for $n \ge 3$ must have degree of mobility $D(g) = 2$ and an infinite discrete projective action on the $2$-dimensional Sinjukov space $\Aspace(g)$.

\begin{conjecture}[Finite index of $\Aff(M,g)$ in $\Proj(M,g)$]\label{conj:finite-index}
Let $(M^n,g)$ \textup{($n \ge 3$)} be a closed, connected, smooth pseudo-Riemannian manifold of indefinite signature $(p,q)$ \textup{($p,q \ge 1$)}. Then the affine subgroup has finite index in the full projective transformation group: $[\Proj(M,g) : \Aff(M,g)] <\nobreak \infty$.
\end{conjecture}

A further natural boundary lies in dropping compactness in favor of \emph{geodesic completeness}. The noncompact complete-flow counterexample $(0,1)_\rho \times N^{n-1}$ of Proposition~\ref{prop:noncompact} is geodesically incomplete, since the $\rho$-geodesics reach the boundary in finite affine parameter $\int_0^1 \frac{d\rho}{2\sqrt{\rho(1-\rho)}} = \frac{\pi}{2} < \infty$. Unlike the Riemannian round sphere, no geodesically complete connected indefinite manifold of constant sectional curvature admits a complete non-affine projective vector field (ruled out for $n \ge 3$ by Kiosak and Matveev~\cite[Theorem~1]{KiosakMatveev2010}, and in all dimensions $n \ge 2$ via the developing map to $\R\mathrm{P}^n$). Under geodesic completeness, Kiosak and Matveev~\cite[Theorem~1]{KiosakMatveev2010} already proved rigidity when $D(g) \ge 3$ and $n \ge 3$ in every indefinite signature, leaving the $D(g) = 2$ geodesically complete noncompact indefinite regime---including non-constant real Jordan blocks of size $k \ge 4$---completely open.

\begin{conjecture}[Geodesically complete noncompact indefinite projective Lichnerowicz--Obata conjecture]\label{conj:complete}
Let $(M^n,g)$ \textup{($n \ge 2$)} be a geodesically complete, connected, smooth pseudo-Riemannian manifold of indefinite signature $(p,q)$ \textup{($p,q \ge 1$)}. Then every complete projective vector field on $(M^n,g)$ is affine.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}

\bibitem{Aldape2025}
T. Aldape,
\emph{Failure of Lichnerowicz-type result in parabolic geometries of real rank at least $3$},
preprint, \texttt{arXiv:2509.12542}, 2025.

\bibitem{Aminova2003}
A. V. Aminova,
\emph{Projective transformations of pseudo-Riemannian manifolds},
J. Math. Sci. \textbf{113} (2003), no.~3, 367--470.

\bibitem{BolsinovMatveev2015}
A. V. Bolsinov and V. S. Matveev,
\emph{Local normal forms for geodesically equivalent pseudo-Riemannian metrics},
Trans. Amer. Math. Soc. \textbf{367} (2015), no.~9, 6719--6749 (\texttt{arXiv:1301.2492}).

\bibitem{BMR2021}
A. V. Bolsinov, V. S. Matveev, and S. Rosemann,
\emph{Local normal forms for c-projectively equivalent metrics and proof of the Yano--Obata conjecture in arbitrary signature. Proof of the projective Lichnerowicz conjecture for Lorentzian metrics},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{54} (2021), fasc.~6, 1465--1540 (\texttt{arXiv:1510.00275}).

\bibitem{BoubelMounoud2016}
C. Boubel and P. Mounoud,
\emph{Affine transformations and parallel lightlike vector fields on compact Lorentzian $3$-manifolds},
Trans. Amer. Math. Soc. \textbf{368} (2016), no.~3, 2223--2262 (\texttt{arXiv:1404.1357}).

\bibitem{BurnsMatveev2021}
K. Burns and V. S. Matveev,
\emph{Open problems and questions about geodesics},
Ergodic Theory Dynam. Systems \textbf{41} (2021), no.~3, 641--684 (\texttt{arXiv:1308.5417}).

\bibitem{DAmbraGromov1991}
G. D'Ambra and M. Gromov,
\emph{Lectures on transformation groups: geometry and dynamics},
Surveys in Differential Geometry \textbf{1} (1991), 19--111.

\bibitem{Erickson2025}
J. W. Erickson,
\emph{Higher rank parabolic geometries with essential automorphisms and nonvanishing curvature},
Transform. Groups \textbf{30} (2025), no.~1, 203--234 (\texttt{arXiv:2202.08881}).

\bibitem{Frances2015}
C. Frances,
\emph{About pseudo-Riemannian Lichnerowicz conjecture},
Transform. Groups \textbf{20} (2015), no.~4, 1015--1022.

\bibitem{Gallot1979}
S. Gallot,
\emph{\'Equations diff\'erentielles caract\'eristiques de la sph\`ere},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{12} (1979), no.~2, 235--267.

\bibitem{KiosakMatveev2010}
V. Kiosak and V. S. Matveev,
\emph{Proof of projective Lichnerowicz conjecture for pseudo-Riemannian metrics with degree of mobility greater than two},
Comm. Math. Phys. \textbf{297} (2010), no.~2, 401--426 (\texttt{arXiv:0810.0994}).

\bibitem{Kobayashi1972}
S. Kobayashi,
\emph{Transformation Groups in Differential Geometry},
Ergebnisse der Mathematik und ihrer Grenzgebiete, Band~70, Springer-Verlag, Berlin--New York, 1972.

\bibitem{LelongFerrand1971}
J. Lelong-Ferrand,
\emph{Transformations conformes et quasiconformes des vari\'et\'es riemanniennes; application \`a la d\'emonstration d'une conjecture de A.~Lichnerowicz},
Acad. Roy. Belg. Cl. Sci. M\'em. Collect. $8^\circ$ (2) \textbf{39} (1971), no.~5, 44~pp.

\bibitem{Matveev2005}
V. S. Matveev,
\emph{Lichnerowicz--Obata conjecture in dimension two},
Comment. Math. Helv. \textbf{80} (2005), no.~3, 541--570.

\bibitem{Matveev2007}
V. S. Matveev,
\emph{Proof of the projective Lichnerowicz--Obata conjecture},
J. Differential Geom. \textbf{75} (2007), no.~3, 459--502 (\texttt{arXiv:math/0407337}).

\bibitem{Matveev2012}
V. S. Matveev,
\emph{Pseudo-Riemannian metrics on closed surfaces whose geodesic flows admit nontrivial integrals quadratic in momenta, and proof of the projective Obata conjecture for two-dimensional pseudo-Riemannian metrics},
J. Math. Soc. Japan \textbf{64} (2012), no.~1, 107--152 (\texttt{arXiv:1002.3934}).

\bibitem{MatveevMounoud2010}
V. S. Matveev and P. Mounoud,
\emph{Gallot--Tanno Theorem for closed incomplete pseudo-Riemannian manifolds and applications},
Ann. Global Anal. Geom. \textbf{38} (2010), no.~3, 259--271 (\texttt{arXiv:0909.5344}).

\bibitem{Mikes1996}
J. Mike\v{s},
\emph{Geodesic mappings of affine-connected and Riemannian spaces},
J. Math. Sci. \textbf{78} (1996), no.~3, 311--333.

\bibitem{Mounoud2021}
P. Mounoud,
\emph{Projective properties of Lorentzian surfaces},
J. Topol. Anal. \textbf{13} (2021), no.~4, 999--1011 (\texttt{arXiv:1610.01408}).

\bibitem{Obata1971}
M. Obata,
\emph{The conjectures on conformal transformations of Riemannian manifolds},
J. Differential Geom. \textbf{6} (1971), no.~2, 247--258.

\bibitem{Tanno1978}
S. Tanno,
\emph{Some differential equations on Riemannian manifolds},
J. Math. Soc. Japan \textbf{30} (1978), no.~3, 509--531.

\bibitem{Zeghib2016}
A. Zeghib,
\emph{On discrete projective transformation groups of Riemannian manifolds},
Adv. Math. \textbf{297} (2016), 26--53 (\texttt{arXiv:1304.6812}).

\end{thebibliography}
\end{document}